\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\LT}{\mathsf{L}}
\usepackage{tikz}

\newcommand{\lin}{\operatorname{span}}
\newcommand{\Herm}{\operatorname{Herm}}

\newcommand{\Pos}{\mathcal{P}}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Reconstruction from Two Probability Tables},pdfsubject={Operational foundations, stability and quantum instruments},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Quantum Reconstruction from\\[.15em] Two Probability Tables}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\newcommand{\Q}{\mathcal Q}
\newcommand{\CP}{\mathrm{CP}}
\newcommand{\Ad}{\operatorname{Ad}}

\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}

\begin{abstract}
Read both arms of a source. Next read the two outer arms of two independent copies, conditional on a successful joint measurement of the inner arms. We give a criterion on these two probability tables for complex quantum state spaces, tensor products and completely positive operation cones. In a finite-dimensional causal theory with local equivalence it suffices to test the doubled generating register with one calibrated informationally complete readout. Opening the same successful outcome in two ways recovers two symmetries. The data force purity and full Schmidt rank and bound the success probability. At fixed nondegeneracy gaps we prove linear stability on fixed registers, including a version with hidden information controlled only on the tested register. The two tables leave branch scales undetermined. With a periodic family of joint measurements and three calibration outcomes, a pooled determinant score characterizes all normalized quantum instruments. Under a separate exact calibration, a single pooled setting gives a linear error bound for implementing any fixed instrument by a finite adaptive circuit.
\end{abstract}

\section{What do two tables determine?}
Suppose a source repeatedly supplies the same bipartite state. Two experiments with this source give joint distributions of the same shape (Figure~\ref{fig:tables}). The first records correlations. The second measures how correlations change when two copies are joined by one successful outcome. Can their relation determine the state space in which the experiment takes place?

There are two obstacles. At the outset there is no reason for the source to be pure, or even for its arms to have complex matrix descriptions. Also, conditioning divides away the probability of the chosen outcome. We exploit the first issue by recovering two linear maps from the same outcome, using both orientations of the source. We deal with the second by stating separate conclusions about rays of events, their closure and jointly normalized tests.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.9cm,thick,
 box/.style={draw,rounded corners=2pt,minimum height=.55cm,fill=blue!4},
 meas/.style={box,minimum width=.91cm}]
\foreach \x in {0,4.15,7.25}{
 \draw (\x-.72,.25)--(\x-.72,1.55) (\x+.72,.25)--(\x+.72,1.55);
 \node[box,minimum width=2.22cm] at (\x,0) {$\omega$};}
\foreach \x in {0,4.15}{\node[meas] at (\x-.72,1.55) {$a_i$};}
\foreach \x in {0,7.25}{\node[meas] at (\x+.72,1.55) {$a_j$};}
\node[box,minimum width=2.4cm,fill=orange!10] at (5.7,1.55) {$b$};
\node at (0,-.78) {\small Direct law $L$};
\node at (5.7,-.78) {\small Conditional law $R$ given $b$};
\end{tikzpicture}
\caption{Time runs upwards. Each line is the same register $T$. The same readout is used at each outer port. The middle outcome need not have a known operator representation.}\label{fig:tables}
\end{figure}

\paragraph{Scope.}
We ask whether a theory admits a pair of laws satisfying a specified test. It uses independent preparation, the ability to connect ports of the given types, and calibration of the readout. Informational completeness and the generating property of a register cannot themselves be inferred from two numerical arrays. The stability bounds are deterministic bounds on laws. Their constants may depend on the size of the requested experiment.

\paragraph{Relation to earlier work.}
Teleportation in general probabilistic theories can be formulated through order isomorphisms \cite{gpt}. Adaptive CHSH investigations \cite{wc,swc} compare different theories through a task, while \cite{maz} bounds deviations by fitting preparations and measurements. Dmello, Ligthart and Gross study iterated swapping \cite{dlg}, and Dmello and Gross classify models exhibiting stability under teleportation \cite{dg}. Matrix multiplication for quantum swapping \cite[Eq.~(11)]{ros} and probability-table determinant ratios for volume changes \cite[Eq.~(13)]{vei} have direct precedents.

The closest comparison is the group-generator experiment of Dmello, Xu, Renou and Gross \cite{dxrg}. They encode symmetries in swapped correlations and impose a hierarchy of tests under iterated teleportation. Their Theorems~14 and~19 construct an effective theory in the qubit case, and their Section~VI treats higher dimensions. We use additional structure of a different kind. Ports have known types, arbitrary finite compositions are available, and the readout on a doubled generator is calibrated. Under local equivalence, opening a single outcome with either orientation of the same source suffices to constrain the given state spaces, composites and rescaled event cones. This does not resolve the question of a finite substitute for the hierarchy under the assumptions of \cite{dxrg}. Network self-testing of Bell measurements \cite{renou} works within a quantum model.

We invoke the homogeneous tensor-square classification and product representation of \cite{qr1}. The propagation step is related to \cite{qr8,qr15}, the infinitesimal argument to \cite{qr9} and the use of observed volumes to \cite{qr11}. Here the symmetries may belong only to a closed cone of rescaled maps on a single square. We prove the required version below.

\paragraph{Two distinct stability questions.}
Section~\ref{sec:stability} allows errors in both laws and constructs common product coordinates. Even with exact laws the two tables can leave branch weights undetermined. Section~\ref{sec:pool} therefore introduces extra measurements. With three calibration branches kept exact, a small determinant deficit at one setting gives two different error rates. Recovering the original labelled branches costs a square root in general. Implementing a prescribed instrument can have linear error because its internal routing labels can be discarded. The latter argument builds on adaptive gate teleportation \cite{gc,nielsen}.

\section{Operational assumptions and the test}
We use finite-dimensional causal operational theories as in \cite[Appendix A]{nakahira}. Systems include the trivial system and all finite composites, with reversible regrouping and swaps. We allow sequential and parallel circuits, finite randomization, conditioning, classical control and coarse-graining. A test is a jointly available finite list of events whose sum is a deterministic channel. Joint availability is part of the specification of a test. A measurement has trivial output. Each effect is binary by merging the other outcomes. Probabilities factor on independent experiments. Conditioning a preparation on an observed outcome is allowed. Dividing a successful event on an unknown input by a success probability does not automatically supply a deterministic channel. Events are identified by equality in every circuit. Some system admits two perfectly distinguishable states.

For each $X$ the normalized preparations form a compact convex base $\Omega_X$ of a closed pointed generating cone $C_X\subset V_X$ over $\R$. Every member of this base is available. The unique deterministic effect $u_X$ gives mass, with $u_{XY}=u_X\otimes u_Y$. Conditioning gives physical substates, positive elements of mass at most one. States and effects separate each other. Mixtures and extension by mass give linear maps on spans.

\paragraph{Local equivalence $\LT$.}
Channels agreeing on all standalone inputs agree with every reference present. This implies $V_{XY}=V_X\otimes_{\R}V_Y$ via products and the ordinary tensor rule for all events \cite[Lemma~2]{qr1}. Indeed, choose a minimal informationally complete measurement on $X$ as below, using $(u_X)$ in dimension one. Its dual vectors $v_i$ have mass one. For internal $\rho$, preparing $(1-t)\rho+t v_i$ after outcome $i$ is physical for small $t>0$. Its channel agrees locally with a mixture of replacement by $\rho$ and the identity. Applying $\LT$ to a joint input $z$ and cancelling replacement gives $z=\sum_i v_i\otimes z_i$, with $z_i$ its conditional substates on $Y$. Product effects give injectivity. Linearity on products now proves the event statement.

\paragraph{Three levels of conclusion.}
Write $\Pos(X,Y)$ for the cone of nonnegative multiples of actual events and $\Q(X,Y)=\overline{\Pos(X,Y)}$. Randomization makes the former convex. For a related distinction between accessible sets and their cones see \cite{selby}. For effects use $E_X,\widehat E_X$, respectively. Both families of cones allow compositions and products. By \emph{quantum geometry} we mean trace-preserving order isomorphisms onto full Hermitian matrix spaces with positive semidefinite cones, simultaneously chosen so each product is the complex tensor product up to a fixed output unitary. We use $\CP$ for the maps whose complex extensions are completely positive. The three conclusions, in increasing strength, are quantum geometry with $\Q=\CP$, with $\Pos=\CP$, and with all finite quantum instruments. The last means precisely all finite families of CP maps with trace-preserving sum, with their given probabilities.

\paragraph{Register.}
Fix $A$ with $\dim V_A>1$ such that every system is a tensor factor of a finite power of $A$, allowing permutations. Test
\[
 T=AA,\qquad n=\dim V_T=(\dim V_A)^2 .
\]
For several elementary types one can take one copy of each in $A$.

Fix a single informationally complete readout $(a_i)_{i=1}^n$. Such a measurement exists. Extend the unit to a basis by physical effects. Randomly select among the extra effects with strictly positive weights summing to one, label success by its index and merge all failures. In the resulting probability coordinates $x_i=a_i(x)$, write $\mathbf 1$ for the all-ones column. Then $u_T=\mathbf 1^{\mathsf T}$ and $W_T$ is the zero-sum subspace.

Prepare a normalized source $\omega$ on $TT$. Record the following two $n\times n$ probability tables.
\begin{enumerate}
\item Read both arms of the source to obtain $L_{ij}=(a_i\otimes a_j)(\omega)$.
\item Prepare $\omega_{12}\otimes\omega_{34}$. On arms $2,3$ perform a binary measurement. Read arms $1,4$ with the same local readout and condition on success of the middle measurement. Denote the resulting table by $R$.
\end{enumerate}
In the \emph{limiting test}, $R$ may be a limit of such conditional tables, varying only the middle measurement. Each success probability must be positive and may tend to zero arbitrarily fast. In the \emph{attained test}, one measurement gives $R$ exactly.

Require the marginal and determinant relations
\begin{equation}\label{eq:pairtables}
 L\mathbf 1=L^{\mathsf T}\mathbf 1=R^{\mathsf T}\mathbf 1,
 \qquad |\det R|=|\det L|>0 .
\end{equation}
Form two real matrices
\begin{equation}\label{eq:pairratios}
 g=RL^{-1},\qquad h=L^{\mathsf T}L^{-1}g .
\end{equation}
Both preserve the zero-sum subspace. Write $g_0,h_0$ for their restrictions. Require that the linear equations $Zg_0=g_0 Z$, $Zh_0=h_0 Z$ on real endomorphisms of $W_T$ have just the scalar solutions. Finally require
\begin{equation}\label{eq:pairsmall}
 |\lambda-1|<\tfrac12
 \quad\text{for every eigenvalue of $g_0$ or $h_0$.}
\end{equation}
These conditions use the two tables alone once the readout is calibrated. A change of readout acts on the tables by simultaneous congruence and on the two ratios by simultaneous similarity.

\begin{theorem}[Two probability tables]\label{th:pair}
Under $\LT$ the existence of a source and a limiting test on $T$ satisfying the stated conditions is equivalent to quantum geometry with $\Q=\CP$ on all systems. The attained version is equivalent to quantum geometry with $\Pos=\CP$ on all systems.

In either version the source and conditional output are pure with full Schmidt rank. The middle effect divided by its success probability, or its limit, spans a rank-one ray of full Schmidt rank.
\end{theorem}

\section{From one square to all systems}
Let $G_X\subset\mathrm{GL}(V_X)$ consist of maps whose two directions belong to $\Q$. This is a closed matrix group relative to $\mathrm{GL}$. Its subgroup $K_X$ preserving $u_X$ is compact, since images of a normalized basis are bounded for both a map and its inverse. Write $W_X=\ker u_X$.

\begin{theorem}[One square]\label{th:square}
Under $\LT$, quantum geometry with $\Q=\CP$ is equivalent to infinitude of $K_T$ and irreducibility of its real action on $W_T$.
\end{theorem}
\begin{proof}
Necessity follows from the unitary conjugations and simplicity of the complexified traceless Lie algebra. For sufficiency we adapt the contraction argument of \cite[Lemmas~5--6 and Proposition~7]{qr9}. Write $\mathfrak g_X,\mathfrak k_X$ for the two Lie algebras. The space $H_X=u_X\mathfrak g_X$ contains $u_X$ by scaling and is invariant under pullback by $K_X$. Averaging over $K_X$ gives a fixed normalized $m_X$.

\emph{Contraction of generators.}
This calculation uses local tomography and closure of the rescaled cones under parallel and sequential composition. It is independent of the irreducibility and infinitude assumptions. Every $Y\in\mathfrak g_{XY'}$ admits local contractions
\[
 L=(\id_X\otimes b)Y(\,\cdot\,\otimes\beta)\in\mathfrak g_X
\]
for states $\beta$ and physical effects $b$ on $Y'$. For $b(\beta)>0$ the same slice of $\exp(tY/k)$ divided by $b(\beta)$ is $I+tL/(kb(\beta))+O(k^{-2})$. Its $k$th power converges to $\exp(tL/b(\beta))$ in $\mathcal Q$ for both signs of $t$. The two limits are inverses. For nonzero $b$ and a zero pairing, approximate $\beta$ by internal normalized states and use closedness of the local Lie algebra. The zero row is immediate. These slices test a spanning set of functionals on the other endomorphism space. Intersecting the two resulting tensor subspaces gives
$\mathfrak g_{XY'}\subseteq\mathfrak g_X\otimes\mathfrak g_{Y'}$.

If $H_T$ is proper, restriction to $W_T$ gives $H_T=\R u_T$ by irreducibility. Lifting local generators gives $H_A=\R u_A$, hence $\mathfrak g_A=\R I\oplus\mathfrak k_A$. In $\mathfrak k_T$ the scalar component then vanishes. Subtract the two local terms, which belong to $\mathfrak k_T$. What remains lies in $\mathfrak k_A\otimes\mathfrak k_A$ and is symmetric for the product of invariant metrics, since the two factors are skew. Its exponential is bounded for all times, so it vanishes.

Thus $\mathfrak k_T$ is the sum of the local copies. For a basis $Z_i$ orthonormal under $-\operatorname{tr}_{\rm lin}(Z_i Z_j)$, the operator $-\sum_i Z_i^2$ is invariant under $K_T$ and self-adjoint in an invariant metric. It is scalar $cI$ on $W_T$. The copies are orthogonal by tracelessness. Using a basis adapted to them, each contributes $cI$ on its local subspace $W_A\otimes m_A$ or $m_A\otimes W_A$, while on $W_A\otimes W_A$ their sum is $2cI$. Thus $c=0$, so all generators vanish on $W_T$ and also on $m_T$. A compact zero-dimensional Lie group is finite, a contradiction.

Consequently $H_T=V_T^*$. Contracting a generator with mass derivative $a\otimes u_A$ against a normalized state and the unit on the second copy gives $a\in H_A$. For both $X=A,T$ the orbit $u_X G_X$ is open in the dual interior by the derivative criterion. It is relatively closed there. If $u_X g_k$ tends to an interior point, then $c u_X\le u_X g_k\le C u_X$ for fixed positive $c,C$. Applying these inequalities to normalized inputs bounds $g_k$ and $g_k^{-1}$ on a basis, giving an invertible subsequential limit in $G_X$. Connectedness fills the interior. In particular $\widehat E_X=C_X^*$ and dual transitivity gives transitivity on the primal interior \cite[Lemma~7]{qr1}.

We now invoke the homogeneous-square theorem \cite[Theorem~16]{qr1}. The cones on $A,T$ are homogeneous, products of states and dual functionals are positive by the effect conclusion, the square is swap invariant and the transitive $G_A$ lifts by identity. The theorem gives a sum of complex matrix cones on $A$ and the corresponding sum over ordered pairs of blocks on $T$.

Normalize the mass on each block to trace by a positive congruence. The sum on $T$ cannot be classical because $K_T$ is infinite. If there were several summands, the subspace of vectors of trace zero in each summand would be nonzero, proper and invariant in $W_T$, since base automorphisms permute the connected components of the pure set and preserve mass. Consequently $T$ and, by the same classification, $A$ are each single matrix cones. Choose trace normalization, and denote their matrix sizes by $r^2,r$ respectively.

\emph{The orientation on the square.}
Every trace-preserving order automorphism of a matrix cone is a unitary conjugation, possibly composed with transpose. Indeed it carries the standard rank-one basis projectors to a perfectly distinguishable orthonormal basis of rays, using its inverse dual to transport the distinguishing effects. It therefore fixes the identity. By spectral decomposition it preserves the trace inner product. The argument on two-coordinate planes in \cite[Lemma~25]{qr1}, after fixing that basis and its uniform superposition by a unitary, gives the assertion. Thus $\mathfrak k_T$ is a nonzero subalgebra of the projective unitary Lie algebra. Identifying the latter with traceless Hermitian matrices, the action by conjugation of $K_T$ on this subalgebra is the state-space action up to an overall minus sign for the transpose component. Irreducibility makes this subalgebra the full projective unitary Lie algebra. Hence every unitary conjugation on $T$ lies in $K_T$.

A state with pure marginal factors, since every conditioning of this marginal is proportional to it and product effects separate. Applying this twice in any decomposition proves product purity. By the two-factor argument of \cite[Lemma~25]{qr1}, the product on $T$ is a unitary conjugation of the ordinary product with possible transposes on the factors. Remove its output unitary and, if necessary, an overall transpose. Write $\tau$ for ordinary transposition. If one relative transpose remained, the representation of a product would be $X\otimes Y^{\mathsf T}$. The ordinary Hilbert-space interchange, a unitary conjugation just shown to belong to $K_T$, composed with the physical swap, would give the map $\tau\otimes\tau$ in the original factor coordinates. Supplying and discarding the second wire would put $\tau$ in $\mathcal Q(A,A)$. Its lift $\tau\otimes\id_A$ would then preserve positivity on $T$, which it fails to do on a maximally entangled projector in the chosen intrinsic matrix representation. Thus the product is the usual tensor product.

\emph{Propagation by two-wire unitaries.}
Use the product coordinates to identify $V_{A^m}$ linearly with $\Herm_{r^m}(\C)$. We have yet to identify its cone. The compact group $K_{A^m}$ contains the placements of all two-wire unitary conjugations, and hence all unitary conjugations. For the induction step, the complexified Lie algebra already contains the local traceless algebras on the first $m-1$ wires and the last wire. A two-wire generator gives a nonzero product of traceless matrices across this cut. Conjugating independently on the two sides spans their entire traceless tensor product by simplicity. These three spaces exhaust the traceless matrices. The case $m=1$ follows by padding.

The state cone contains a product rank-one projector, and the closed effect cone contains its trace-paired functional by the local result on $A$. Acting on both by all the unitaries gives every rank-one projector and functional. Positivity therefore sandwiches the state cone between two copies of the positive matrix cone, and also gives the full closed effect cone. For any factor $X$ of $A^m=XY$ every mathematical dual effect on $X$ lifts by discarding $Y$ and belongs there to the full closed effect cone. Restriction by a fixed preparation on $Y$ gives the full closed effect cone on $X$ as well. Thus all dual rows between zero and the unit can be used in the pure-marginal argument, even for cones of maps considered abstractly. States with a fixed pure marginal on $Y$ form a face isomorphic to the base on $X$. Faces of matrix cones are matrix cones on subspaces. The simultaneous product result \cite[Lemma~25]{qr1} now gives compatible coordinates everywhere.

Each map in $\Q$ preserves positivity with a copy of its input and hence is CP \cite{choi}. Conversely prepare the normalized Choi matrix of any nonzero CP map and contract its input leg against a maximally entangled projector on the input and a copy. This projector belongs to the closed effect cone, and the contraction gives the desired map up to a scalar \cite[Lemma~6]{qr3}. This proves sufficiency.
\end{proof}

The proof also works directly for a locally tomographic family of bases with closed cones of maps containing preparation rays, units, separating effects, swaps and identities, preserving positivity and closed under sequential and parallel composition. Neither classical flags nor physical attainment of inverses entered the proof.

\section{Recovering symmetries and entanglement}
\begin{proof}[Proof of Theorem~\ref{th:pair}]

\emph{Recovering two operations from the same outcome.}
In the chosen coordinates the correlation map of $\omega$ from effects to states is exactly $L$. For a middle success effect $b_k$ of probability $p_k>0$, define the matrix $B_k$ by
\[
 y^{\mathsf T} B_k x=b_k(y\otimes x)/p_k .
\]
Contracting the two copies gives the conditional table $R_k=LB_kL$. Thus
\[
 B_k\longrightarrow B=L^{-1}RL^{-1}\in\widehat E_{TT},
 \qquad g=LB,\quad h=L^{\mathsf T}B .
\]
In the attained case $B\in E_{TT}$. Contracting a single prepared copy with the same effect and leaving one input open puts $g$ in $\mathcal Q$. Swapping the source arms puts $h$ in $\mathcal Q$ as well. This use of an open input is a consequence of circuit composition and requires no further experimental data.

By \eqref{eq:pairtables}, $\mathbf 1^{\mathsf T}g=\mathbf 1^{\mathsf T}h=\mathbf 1^{\mathsf T}$ and $|\det g|=|\det h|=1$. Each matrix maps the compact convex base into itself while preserving its relative volume, since the determinant on $W_T$ is the same as on $V_T$. A proper compact convex subset misses a relatively open part of the interior, so both maps are onto. The group of base automorphisms is compact, as is seen by bounding images of a normalized basis for each map and its inverse. Positive powers of each map accumulate at the identity or attain it periodically, by taking differences of exponents in a convergent subsequence. Their inverses therefore belong to $\mathcal Q$.

\emph{Irreducibility and infinitude.}
The two maps belong to the compact group $K_T$. In a $K_T$-invariant inner product on $W_T$, the orthogonal projection onto any common invariant subspace commutes with both restrictions. The scalar commutant condition gives irreducibility. By \eqref{eq:pairsmall}, the orthogonal maps $g_0,h_0$ have operator distances from the identity bounded by some $\delta<1/2$. At least one is nonscalar since $\dim W_T\ge2$. Start with such a generator $Z$. Whenever $Z$ is nonscalar, one of $X=g_0,h_0$ fails to commute with it. Then
\[
 I\ne Z'=ZXZ^{-1}X^{-1},\qquad
 \|Z'-I\|=\|ZX-XZ\|\le 2\delta\|Z-I\| .
\]
The inequality follows by expanding the commutator of $Z-I$ and $X-I$. The only scalar orthogonal map within distance one of $I$ is $I$, so iteration gives infinitely many elements.

Theorem~\ref{th:square} gives quantum geometry and $\Q=\CP$.

\emph{Attainment.}
On $T^m$, for any CP map $F$ on that register, prepare up to scale
\[
 \big((F\circ(g^{-1})^{\otimes m})\otimes\id\big)\omega^{\otimes m}
\]
with the arms grouped by type. It is positive since $g^{-1}\in\Q=\CP$. Contract against $B^{\otimes m}$, available up to scale in the attained case. Since $LB=g$, this gives $F$. For any $X,Y$ pad to a power containing $XY$, extending the target map by discarding unused inputs and preparing fixed unused outputs. Supplying and discarding the padding gives $\Pos(X,Y)=\CP(X,Y)$.

\emph{Purity forced by the tables.}
Use trace-paired Hermitian coordinates, ordinary transpose $\tau$ and the output-first unnormalized Choi convention
\[
 J(M)=\sum_{i,j}M(|i\rangle\langle j|)\otimes|i\rangle\langle j|.
\]
Let $E_B$ be the operator with $\Tr[E_B(y\otimes x)]=\Tr[y B(x)]$. Testing on matrix units gives $J(L\tau)=\omega$, $J(B\tau)=E_B$ and $J(\tau B)=E_B^{\mathsf T}$. Thus $L\tau$ and $\tau B$ are CP by the Choi criterion. Their product $g$ has completely positive inverse, so both factors have completely positive inverses. Each such map has a single invertible Kraus operator up to combining proportional terms. Indeed every product of inverse and forward Kraus operators is a scalar multiple of the identity by its Choi rank one, and some product is nonzero. Fixing one such invertible inverse Kraus operator forces all forward ones to be proportional. This proves the rank and Schmidt assertions for $\omega$ and $B$. The output has correlation map $gL$, so the assertion follows for it as well.

\emph{Realizing the test in every complex dimension.}
For a tested $d$-level system, $d\ge2$, let $\Phi$ be the projector onto $d^{-1/2}\sum_j |jj\rangle$. Prepare
\[
 \omega=(U\otimes I)\Phi(U^\dagger\otimes I)
\]
and use the effect $\Phi$ on the middle arms. Its probability is $d^{-2}$. When $\mathcal Q=\CP$, approximate this effect by rescaled physical effects. The scalar cancels in conditioning and the limiting denominator before rescaling back is nonzero. When $\Pos=\CP$, a positive multiple is attained. In trace coordinates,
\[
 L(X)=UX^{\mathsf T}U^\dagger/d,\qquad B(X)=dX^{\mathsf T},\qquad
 g=\operatorname{Ad}_U,\qquad h=\operatorname{Ad}_{U^{\mathsf T}},
\]
where $\operatorname{Ad}_U(X)=UXU^\dagger$. Thus the marginals and volumes agree.

To choose $U$, let $D=\operatorname{diag}(2^0,2^1,\ldots,2^{d-1})$ with entries $D_{jj}=2^{j-1}$, take a real skew-symmetric $J$ having no zero off the diagonal, and set $H=D+iJ$, $U=\exp(itH)$ for sufficiently small $t>0$. Both conjugations satisfy \eqref{eq:pairsmall}. On complexifying the traceless Hermitian space, any common commuting endomorphism commutes with $\operatorname{ad}_H$ and $\operatorname{ad}_{H^{\mathsf T}}$, where $\operatorname{ad}_H(X)=[H,X]$. Indeed for small $t$ the exponential separates the distinct eigenvalues of each generator, so polynomial interpolation recovers the generator. The endomorphism thus commutes with $\operatorname{ad}_D$ and $\operatorname{ad}_J$. The nonzero ordered differences $D_{ii}-D_{jj}$ are distinct by factoring out the largest power of two. The matrices $(\operatorname{ad}_D)^kJ$ for $0\le k<d(d-1)$ therefore span all off-diagonal matrix units by Vandermonde inversion. Their brackets give the traceless diagonals. Since the adjoint action respects brackets, the endomorphism commutes with the full adjoint action of $\mathfrak{sl}_d(\C)$. Simplicity and Schur's lemma give a scalar \cite{etingoflie17,etingofrep17}, necessarily real for a real endomorphism. This realizes the test.
\end{proof}

For a related shrinking-commutator argument see \cite[Eq.~(13) and Lemma~3]{sk}. The spectral bound establishes infinitude even if each of the two ratios separately has finite order. Indeed one can round the eigenphases of the displayed $U$ to rational multiples of $2\pi$ with arbitrarily small error. The strict spectral bound persists, and the commutant equations retain maximal rank modulo scalars by openness. All equalities in the test concern exact probability laws or their specified limits.
\begin{corollary}[Success probability and entanglement from the two tables]\label{cor:pairprob}
Under Theorem~\ref{th:pair}, write $n=d^2$ and let $m$ be the unique common fixed column of $g,h$ with $\mathbf 1^{\mathsf T}m=1$. If $p$ is the observed success probability, or its upper limit for a limiting test, then
\begin{equation}\label{eq:pairprob}
 p\le p_*=\frac{1}{n\,m^{\mathsf T}L^{-1}m}
       =\frac{1}{\sum_{j=1}^d\lambda_j^{-1}}\le\frac1n ,
\end{equation}
where $\lambda_j$ are the Schmidt probabilities of the source. For each of the source, output and trace-normalized middle effect, the largest squared overlap with a maximally entangled vector is at least $n p_*$. The equality $p_*=1/n$ holds exactly when $R\mathbf 1=L\mathbf 1$. At $p=1/n$ the successful effect is a maximally entangled projector, taking the subsequential limit with success probability tending to $p$ in the limiting test.
\end{corollary}
\begin{proof}
In quantum coordinates $g,h$ are unitary conjugations by the Kraus argument and normalization. They fix $I/d$, uniquely among trace-one vectors by irreducibility on the traceless space of dimension at least three. Thus $m$ represents $I/d$. Write $L(X)=A X^{\mathsf T}A^\dagger$ and $g=\operatorname{Ad}_V$ with $V$ unitary. The squared singular values of $A$ are the $\lambda_j$. Since $B=L^{-1}g$, the unnormalized Choi operator of $\tau B$ is generated by $A^{-1}V$. This operator is the full transpose of the effect operator for $B$. Hence that effect has trace $\sum_j\lambda_j^{-1}$, also given in the observed coordinates by $n m^{\mathsf T}B m=n m^{\mathsf T}L^{-1}m$. Its multiple by $p$ is bounded above by the identity, passing to a subsequence if needed. Rank one and Cauchy--Schwarz give \eqref{eq:pairprob}. In the full quantum theory the upper bound $p_*$ is attained by scaling the effect to a projector.

The three lists of Schmidt probabilities are $\lambda$, $\lambda$ and $(p_*/\lambda_j)_j$. Each list $\mu$ has $\sum_j\mu_j^{-1}=1/p_*$. Matching Schmidt bases gives squared overlap $(\sum_j\sqrt{\mu_j})^2/d\ge d^2p_*$ by convexity of $s\mapsto s^{-2}$. Finally $p_*=1/n$ means precisely $L\mathbf 1=m$ by equality in Cauchy--Schwarz. This implies $R\mathbf 1=L\mathbf 1$. Conversely the latter equality and \eqref{eq:pairtables} make $L\mathbf 1$ a common fixed column, so it is $m$.
\end{proof}

Within quantum theory a related obstruction is that a mixed $d$-by-$d$ state cannot be converted by single-copy local filtering into a maximally entangled state of full dimension with positive probability \cite[Section~VI]{hhh}. Here the matrix description is itself inferred. The reciprocal sum for a specified pure resource and a matched projective outcome occurs in probabilistic teleportation \cite[Eqs.~(19)--(20)]{kur}. Here the resource description follows from the laws, and the fixed column evaluates the bound directly.

\paragraph{A degeneracy constraint.}
At least two Schmidt probabilities must agree. Otherwise take the same eigenbasis on both arms for their equal marginal. If $A$ is the amplitude matrix in this basis, both $AA^*$ and $A^*A$ are the same simple diagonal matrix. Hence $A$ commutes with it and is diagonal. The source is swap invariant, so $L=L^{\mathsf T}$ and $g=h$, contradicting the scalar commutant condition in dimension greater than one.

\subsection{When the conditional law is just a relabelling}
There is a version in which the second law can be predicted by permuting the rows of the first. Verifying this prediction still requires the second experiment. The freedom to choose a suitable readout is part of the existence statement.

\begin{corollary}[One distribution up to a permutation]\label{cor:perm}
Under $\LT$ both equivalences of Theorem~\ref{th:pair} hold with the following alternative test on $T$. Require an invertible $L$ and a permutation matrix $P$ such that
\begin{equation}\label{eq:pairperm}
 L\mathbf 1=L^{\mathsf T}\mathbf 1=\mathbf 1/n,\qquad R=PL .
\end{equation}
Compute from the source and the permutation
\[
 H=L^{\mathsf T}L^{-1},\qquad H'=PHP^{-1}.
\]
Require that the common real commutant of $H,H'$ on the zero-sum space be scalar, and $|\lambda-1|<1/2$ for each eigenvalue of $H$ there. The three rays of Theorem~\ref{th:pair} are then maximally entangled.
\end{corollary}
\begin{proof}
The same contractions put $g=P$ and $h=HP$ in $K_T$, hence also $H,H'$. These last two maps have identical spectra. The shrinking commutator argument applied to them gives infinitude and irreducibility, and Theorem~\ref{th:square} gives the geometry and closed cones. Attainment and purity follow from $LB=g$ exactly as before. Every invariant subspace for $g,h$ is invariant under $H,H'$ since the maps are invertible. Now $R\mathbf 1=L\mathbf 1$ implies maximal entanglement by the fixed-column argument of Corollary~\ref{cor:pairprob}.

For the converse, the Hilbert dimension $d$ of the generator square is at least four. Put $\zeta=e^{2\pi i/d}$, $D=\operatorname{diag}(1,\zeta,\ldots,\zeta^{d-1})$. Choose a readout of $n=d^2$ equally traced effects in which conjugation by $D$ is a permutation $P$ of $d$ disjoint $d$-cycles. Here is why such a readout exists even with restricted physical measurements. On complexifying Hermitian matrices, the matrix units give each $d$th root of unity as eigenvalue with multiplicity $d$ for conjugation by $D$. The permutation has the same multiplicities. Removing the identity direction and the all-ones direction respectively yields equivalent real representations, by pairing conjugate eigenspaces and using real bases at real eigenvalues. Take an intertwining isomorphism from traceless Hermitian matrices to the zero-sum subspace, and extend it by zero on the identity. Write its coordinate functionals as $b_i$. The effects
\[
 a_i=u_T/n+\epsilon b_i
\]
give the required readout for small $\epsilon>0$. Indeed, in any existing informationally complete readout basis of $n$ effects the coefficient matrix has column sums one and tends to the strictly positive matrix with entries $1/n$. Thus classical postprocessing implements it.

Set $F=\sum_{j=1}^{d-1}2^{j-1}|j\rangle\langle j+1|$, $J=F-F^\dagger$, and choose the source of Theorem~\ref{th:pair} with $U=\exp(-tJ/2)$ for small positive $t$. Take $B=L^{-1}\operatorname{Ad}_D$ in trace coordinates. It equals $d\tau\operatorname{Ad}_{U^\dagger D}$, hence is a positive multiple of a maximally entangled effect. As before it is attainable up to scale or approximable up to scale, according to the hypothesis. Its contraction $LBL=\operatorname{Ad}_D L$ is normalized and gives $R=PL$. The source marginals are maximally mixed and give the required uniform distributions.

In these coordinates $H=\operatorname{Ad}_{\exp(tJ)}$ and $H'=\operatorname{Ad}_{\exp(tDJD^\dagger)}$. The spectral bound holds for small $t$. As before, a common commuting endomorphism on the complexified traceless space commutes with the adjoint Lie algebra actions of $J$ and $DJD^\dagger$. These span the actions of $F,F^\dagger$ since $DJD^\dagger=\zeta^{-1}F-\zeta F^\dagger$ and $\zeta\ne\zeta^{-1}$. For the diagonal $[F,F^\dagger]$ the successive differences of diagonal entries are
\[
 2c_j-c_{j-1}-c_{j+1},\qquad c_j=4^{j-1}\ (1\le j<d),\qquad c_0=c_d=0 .
\]
They are distinct, since the first is $-2$, the interior ones are $-9\cdot4^{j-2}$ and the last is positive. Vandermonde inversion with this diagonal isolates each adjacent upper matrix unit from $F$, and each adjacent lower one from $F^\dagger$. These generate $\mathfrak{sl}_d(\C)$ under brackets. The scalar commutant follows as in Theorem~\ref{th:pair}.
\end{proof}

\subsection{A rational example on the square of a qubit}
Use all four effects $(I+(s_x X+s_y Y+s_z Z)/2)/4$ on each qubit, where $X,Y,Z$ are Pauli matrices and $s_a=\pm1$ with $s_xs_ys_z=1$. They are independent and strictly positive. Order the triples lexicographically with $+1$ first. Use their products $a_i$ on $T$, with the second index fastest. Take
\[
 H=\operatorname{diag}(1,2,4,8)+iJ,\quad
 J_{jk}=\operatorname{sgn}(k-j),\quad
 U=(100 I+iH)(100 I-iH)^{-1}.
\]
The source has amplitude matrix $U/2$, the middle projector amplitude $I/2$, and the conditional output amplitude $U^2/2$. Thus for $S=U,U^2$ the corresponding entries are $\Tr(a_i S a_j^{\mathsf T} S^*)/4$. The common marginal and fixed column are $\mathbf 1/16$. Direct evaluation gives
\[
 \det L=\det R=2^{-112},\qquad p=p_*=1/16 .
\]
The squared spectral distances are at most $16\|H\|_F^2/100^2=97/625$ by $\|U-I\|\le2\|H\|_F/100$.

For the determinant, the one-qubit readout in the orthonormal Pauli basis has absolute determinant $2^{-5}$. Its tensor square has absolute determinant $2^{-40}$. Transposition of size four has six negative directions and the correlation map includes a factor $1/4$ on sixteen coordinates. These factors give the stated signs and powers after accounting for the readout on both arms.

For each $M=g,h$ form $M'_{ij}=M_{ij}-M_{i,15}$ for $0\le i,j<15$ in the basis $e_j-e_{15}$. Stack $I\otimes (M')^{\mathsf T}-M'\otimes I$ vertically. Reducing rational entries modulo 13 and eliminating columns from left to right gives 224 pivots in 225 columns. Equivalently, in each column exchange the first available row with nonzero residue into the pivot position, multiply by the inverse residue and subtract multiples below. Since the identity is in the kernel, this proves rank 224 over $\R$.

\subsection{Three separations}
\paragraph{Testing $A$ alone can fail.}
The two-site convex body below is precisely the one in \cite[Theorem~19]{dxrg}. We use its extension to arbitrary words to separate the single-site and doubled-generator hypotheses.
Take qubit words with bases the convex hulls of tensors of pure singletons and maximally entangled pairs on disjoint sites. Allow these preparations, permutations, destructive single-site POVMs, destructive maximally entangled bases on pairs and finite classical circuits. The bases are compact. A refined singleton contraction leaves at most a singleton partner. Projecting two sites from different pairs onto a maximally entangled vector joins the partners into another such pair by multiplication of unitary amplitude matrices up to scale. With only one partner left the result is a singleton, and measuring an entire pair leaves a scalar. This proves closure under conditioning. Product readouts separate the full spans, giving $\LT$. The dimension-two construction in the proof of Theorem~\ref{th:pair} passes on a single site. On two sites the extreme set is the disjoint union of product rays and maximally entangled rays, two separated compact sets, whereas the pure rays of a matrix base form a connected space.

\paragraph{Limits need not be attained.}
Keep all quantum preparations on qubit words and allow permutations, destructive single-site POVMs, and destructive measurements on larger blocks with every effect positive definite. Use only finite circuits with the stated classical operations. Noisy Bell projectors approach the desired effect, so the limiting test holds. In each refined branch of a destructive circuit, bound every multi-site effect above and below by positive multiples of the identity. For a fixed path all measured sets are disjoint and prepared ancillas can be contracted at the end. Thus each nonzero branch is bounded on both sides by positive multiples of a product of single-site effects on the input (identities on unmeasured sites). Its support is a product subspace. A positive sum equal to an entangled rank-one ray would require each nonzero term to have that ray as support, which is impossible.

\paragraph{Rays do not determine joint normalization.}
Instead allow on larger blocks just destructive binary tests $\{E,I-E\}$ with $0\le E\le I/2$. A scaled Bell projector is attained. Yet a Bell basis measurement on two input qubits is impossible. Start from the full-rank mixed input and choose the second outcome of each multi-site test and any positive-probability singleton outcome along a finite path. The second outcome always has probability at least $1/2$. The same support argument on this path contradicts assignment to any entangled rank-one outcome. These last two circuit models have all quantum states and product readouts, hence satisfy $\LT$.

\section{Linear stability on fixed registers}\label{sec:stability}
We now allow the readouts to miss information. We first state a result that does not assume $\LT$. Compare locally tomographic shadows \cite{shadows} and approximate simulations \cite{mg}. Here the estimate concerns the image under the specified readout. A transformation need not act exactly on the quotient by hidden information. All error estimates below are for fixed register sizes. The issue is to keep the constants independent of the actual state dimensions and of the success probability.

Fix a finite alphabet of elementary wires. The systems are their finite tensor words. On each letter $a$ choose a physical readout with a fixed number $n_a\ge2$ of outcomes. For a word $X$ write $\pi_X$ for its vector of product probabilities and $n_X$ for its length as a vector, so $n_{XY}=n_X n_Y$. Let
\[
 \delta_X=\sup_{\pi_Xx=\pi_Xy}|f(x)-f(y)| ,
\]
where $x,y$ are normalized states and $f$ ranges over all physical binary outcomes on $X$. This quantity tests hidden information, including that accessible only to a joint measurement. The actual state dimension may vary.

Let $A$ contain each letter once, $T=AA$, $D=\prod_a n_a$ and $n=n_T=D^2$. Use the product readout on $T$ in the two experiments. The number $D$ will be the Hilbert dimension of $T$.

\paragraph{Gaps and residuals.}
Fix $\kappa>0$ and require $\sigma_{\min}(L)\ge\kappa$. Form $g,h$ as in \eqref{eq:pairratios}. Compress them by orthogonal projection to the zero-sum space and call the compressions $g_0,h_0$. Require
\[
 \|[Z,g_0]\|_F^2+\|[Z,h_0]\|_F^2\ge\kappa^2\|Z\|_F^2
 \quad(\Tr Z=0),
\]
where $\|\cdot\|_F$ is the Frobenius norm. Require the eigenvalues of both compressions to be within $1/2-\kappa$ of one. Require each of the two marginal differences in \eqref{eq:pairtables} to have Euclidean norm at most $\epsilon$ and the two absolute determinants to differ by at most $\epsilon$. The gaps prevent the limit from losing rank, irreducibility or the strict spectral inequality.

\begin{theorem}[Linear stability]\label{thm:hidden}
Assume the gaps and residual bounds above for an actual middle success with probability $p>0$. Suppose
\[
 \delta_T\le p\epsilon.
\]
For sufficiently small $\epsilon>0$ all $n_a$ are squares. There are linear isomorphisms $J_a:\R^{n_a}\to\Herm_{d_a}(\C)$ with $d_a=\sqrt{n_a}$ taking coordinate sum to trace. They and their inverses are uniformly bounded. Use their products $J_X$ and write $\Pi_X=J_X\pi_X$. For any fixed finite list of registers and instrument types (input, output, label count and reference), one can choose these coordinates so that
\begin{enumerate}
\item $J_TgJ_T^{-1},J_ThJ_T^{-1}$ are within $O(\epsilon)$ of unitary conjugations. The Hausdorff trace-norm distance of $\Pi_X\Omega_X$ to the density matrices is $O(\epsilon)$.

\item Given a quantum instrument $(F_i:X\to Y)$ there is a physical instrument with successful outcomes $(D_i)$ and possibly a failure outcome, and a common scalar $c>0$, such that for any specified fixed reference $R'$,
\begin{equation}\label{eq:scaled}
 \sup_{\omega\in\Omega_{XR'}}
 \sum_i\|\Pi_{YR'}((c D_i\otimes\id_{R'})\omega)
           -(F_i\otimes\id)\Pi_{XR'}\omega\|_1=O(\epsilon).
\end{equation}
\item Conversely, for every actual instrument $(D_i)$ without failure, there is a quantum instrument $(F_i)$ for which the left side of \eqref{eq:scaled} with $c=1$ is $O(\epsilon+\delta_X)$.
\end{enumerate}
No ambiguity bound on longer words is needed for (1) and (2), or on the reference in (3). The scalar $c$ in (2) need not be bounded.

Constants and smallness thresholds may depend on the counts, gaps and finite list. No uniformity in word length is asserted.
\end{theorem}

\begin{corollary}[Calibrated local tomography]\label{cor:cal}
Under $\LT$ with $n_a=\dim V_a$ and informationally complete letter readouts, the conclusions hold for attained or limiting data without a success floor or ambiguity test. Furthermore the closed rescaled cones $\Q(X,Y)$ in these coordinates and the CP cones have Hausdorff distance $O(\epsilon)$ on their intersections with the unit Frobenius ball.
\end{corollary}

The proof has three steps. First, the laws give qualitative convergence in product coordinates. Next, moments and consistency on overlapping placements give a linear estimate for the two ratios. Finally, we use two postselected circuits with small derivatives to transfer this rate to states and effects. The last step requires only bounded lengths of words chosen to a fixed coarse precision.

\subsection{Opening a branch and taking a limit}
Take any sequence with $\epsilon\downarrow0$. It suffices to establish the assertions on a subsequence with bounded constants, since otherwise a violating sequence could be chosen with required constants tending to infinity.

Each column of $L$ is the visible vector of a subnormalized conditional state. Normalizing columns preserves the lower singular value bound. Marginalizing gives a spanning list on each letter with uniformly bounded right inverse, since the fixed marginalization matrix has full row rank. By Cauchy--Binet select $n_a$ normalized states on each letter with uniformly invertible visible columns. Products work on every fixed word.

Write $j_X$ for the resulting linear section of $\pi_X$ taking the visible basis to these physical inputs. On each fixed word $j_X$ expresses a vector as a signed combination of states with total absolute coefficient at most a fixed constant times its norm. In particular, for normalized $x$,
\[
 |f(x)-f j_X\pi_X x|\le C_X\delta_X .
\]
Indeed the positive and negative terms of $x-j_X\pi_X x$ have equal bounded mass and identical visible vectors. This also holds for every outcome of a circuit, including one with other inputs fixed.

Write $(a_i)$ for the product readout on $T$ and $b$ for the successful middle effect. Let $U_1,U_2:T\to T$ be the two actual events formed by opening the third arm and using the first source in its original and reversed order, respectively. Define a matrix $N$ by $y^{\mathsf T}N x=b(j_Ty\otimes j_Tx)$. Conditioning first on each outer readout in the two-copy experiment gives
\[
 p R=LNL+O(\delta_T),\quad
 \pi_T U_1 j_T=LN+O(\delta_T),\quad
 \pi_T U_2 j_T=L^{\mathsf T}N+O(\delta_T).
\]
Indeed for the first equality, the two conditional inputs of $b$ have visible vectors given by the corresponding row and column of $L$. Replace each by its section in turn. When the other input has already been replaced, expand it into a signed combination of states with bounded absolute coefficient sum. This proves the other two estimates as well with the open input supplied by the section. Thus, writing $M_1=g,M_2=h$,
\begin{equation}\label{eq:hiddenstep}
 \|\pi_{TR'}((p^{-1} U_i\otimes\id_{R'})\omega)
       -(M_i\otimes I)\pi_{TR'}\omega\|_1=O(\epsilon)
\end{equation}
for every normalized $\omega$ on $TR^{\prime}$, with any fixed reference $R^{\prime}$. First apply the estimates and the section replacement on $T$, using $\delta_T/p\le\epsilon$. Then condition on each reference readout outcome and add the errors with their substate masses. The norm here is the coordinate $\ell^1$ norm. In particular the rescaled output mass is $1+O(\epsilon)$ for every input.

\emph{A limiting model on visible vectors.}
Extract simultaneous Hausdorff limits $\mathcal K_X$ of the visible normalized bases for all words along a sequence with $\epsilon\to0$, and take limits of the two ratios. The bases span by the section construction. Products, swaps, discards and conditioning by coordinate outcomes pass to these limits. For the last assertion condition before taking the limit and use compactness of the probability simplex, including when the mass tends to zero. On these tensor spaces consider the closed cones of all linear maps $M:X\to Y$ such that
\[
 (M\otimes I_Z)\R_+\mathcal K_{XZ}\subseteq\R_+\mathcal K_{YZ}\qquad\text{for every word }Z .
\]
They compose and tensor by applying one factor at a time. They contain all preparable rays of the limiting bases, the units and the coordinate effects.  The square argument uses no assumption about distinguishable flags, so it applies to these cones even if an original flag has lost its visibility.

Both limiting ratios lie in these cones by \eqref{eq:hiddenstep}. The exact marginal and volume relations, commutant gap and spectral test put them in the normalization-preserving automorphism group with both directions in the cones, generating an infinite subgroup acting irreducibly on $W_T$. Apply Theorem~\ref{th:square}. This yields quantum product coordinates for the limiting visible bodies, and the limiting ratios generate a dense subgroup of the projective unitary group because the infinite compact closure has nonzero Lie algebra invariant under the pair, hence the entire traceless space as in Theorem~\ref{th:square}. On words we use the ordered tensor products, absorbing output unitaries into their identifications.

\subsection{Controlling a common product coordinate system}
Write $G_r'$ for the group of unitary conjugations on $\Herm_r(\C)$, $\mathfrak l_r$ for its Lie algebra and $p_r(x)=I\Tr(x)/r$. All distances on fixed matrix spaces may use Frobenius norms. In the following two lemmas the implicit bounds concern the given convergent sequences.

\begin{lemma}[Choosing coordinates by moments]\label{lem:moment}
In trace-one space let compact convex bodies $K$ tend in Hausdorff distance to the density matrices of size $r$. There are trace-preserving linear changes $H\to I$ with the following property. Suppose linear maps $M$ tend to elements of $G_r'$, send $K$ into its positive hull, and satisfy
\[
 \Tr\circ M=\Tr+O(\epsilon),\qquad |\det M|=1+O(\epsilon).
\]
Then $\operatorname{dist}(H M H^{-1},G_r')=O(\epsilon)$. The same $H$ works for any fixed finite list.
\end{lemma}
\begin{proof}
Translate the centroid of $K$ to $I/r$ and whiten its covariance on the traceless space to match that of the limiting body. These affine changes extend to trace-preserving linear maps tending to the identity. Indeed all moments of normalized volume converge under this Hausdorff convergence by convergence of the indicators off the boundary. The limiting covariance is a positive scalar matrix in the Hilbert--Schmidt metric by irreducibility of the conjugation action. Use these new coordinates first.

The projective map $x\mapsto Mx/\Tr(Mx)$ sends $K$ injectively into itself. Its absolute Jacobian is $|\det M|/(\Tr(Mx))^{r^2}$, as is seen by taking the determinant with the radial vector and a tangent basis. Thus it misses at most $O(\epsilon)$ of the volume and changes integrals of fixed bounded polynomials by $O(\epsilon)$. Removing the denominator introduces another $O(\epsilon)$ error. The first two moments now imply $M(I/r)=I/r+O(\epsilon)$ and orthogonality up to $O(\epsilon)$ on the traceless subspace. Polar decomposition there yields an orthogonal map $Q$ which, extended by fixing $I/r$, satisfies $M=Q+O(\epsilon)$. Every fixed centered moment tensor of $K$ is $Q$-invariant up to $O(\epsilon)$.

In the orthogonal group on the traceless space, the joint stabilizer of all centered moments of the limiting body preserves that body. For each direction its supporting value is obtained by adding a large constant to the linear functional and taking limits of its $L^m$ norms under normalized volume. The converse follows by invariance of volume. The stabilizer is therefore $G_r'$ with the possible transpose component, by the order-automorphism argument of Theorem~\ref{th:square}. Finitely many moments already have this joint stabilizer. Indeed the closed subgroups fixing the initial segments form a descending chain in a compact Lie group. Their dimensions stabilize, then their identity components coincide, and only finitely many components remain.

Let $v$ be this finite tuple for the limiting body. Its orthogonal orbit in tensor space is a compact smooth submanifold. In a neighborhood of this orbit, nearest-point projection is smooth and equivariant. This follows by the inverse function theorem on the normal bundle along the zero section and compactness, which excludes two distinct nearest points converging to the same point of the orbit. Project the tuple of $K$ to the orbit. The projected tuple is still invariant up to $O(\epsilon)$ under every $Q$. An orthogonal change tending to the identity carries it to $v$ by a local section of the orbit map. In these coordinates $Q$ is within $O(\epsilon)$ of the stabilizer, again by the local section applied to $Qv$. Its limit excludes the transpose component. Combining the coordinate changes proves the claim.
\end{proof}

\begin{lemma}[Overlapping copies force product coordinates]\label{lem:overlap}
Use matrix spaces of sizes $d_a\ge2$ on the letters and their standard products on $T$ and $B=TT$. Allow every injection $\sigma$ from the ordered slots of $T$ to matching letter slots in $B$, including permutations of equal letters within one copy. For such a placement write $M^\sigma$ for the operator on those slots extended by the identity. Suppose trace-preserving invertible matrices $H,J$ on $T,B$ tend to the identity. Let $C_1,C_2\in G_D'$ tend to a pair generating a dense subgroup of $G_D'$. Suppose for all placements and $i=1,2$,
\begin{equation}\label{eq:align}
 \operatorname{dist}\big(J(H^{-1}C_iH)^\sigma J^{-1},G_{D^2}'\big)=O(\epsilon).
\end{equation}
There are trace-preserving changes $L_a\to I$ on the individual letters such that in the product coordinates the two operators $H^{-1}C_iH$ are within $O(\epsilon)$ of elements of $G_D'$.
\end{lemma}
\begin{proof}
We first compute the kernel of the linearized condition at $H=J=I$ for the limiting pair. Write $Y,Z$ for variations of $H,J$, respectively, with zero trace output. Multiplying the first variation on the right by the inverse of $C_i^\sigma$ gives
\[
 (Z-Y^\sigma)-C_i^\sigma(Z-Y^\sigma)(C_i^\sigma)^{-1}\in\mathfrak l_{D^2}.
\]
The condition passes to products and inverses by invariance of the Lie algebra, hence to the whole $G_D'$ on these slots. Average over it. Its commutant on the slots is spanned by the identity and $p_D$, by the trivial and absolutely irreducible traceless representations. Therefore for each placement,
\begin{equation}\label{eq:tan}
 Z=Y^\sigma+W_\sigma+I_T\otimes M_\sigma+p_D\otimes N_\sigma ,
 \qquad W_\sigma\in\mathfrak l_{D^2},
\end{equation}
where the last two terms use that placement and its complement.

Fix the first copy of $T$ and contract all endomorphism slots of the second copy by the product of the functionals
\[
 c_a(F)=\frac{\operatorname{tr}_{\rm lin}((I-p_{d_a})F)}{d_a^2-1}.
\]
Here $\operatorname{tr}_{\rm lin}$ is the real trace of a linear operator. Thus $c_a(I)=1$, $c_a(p_{d_a})=0$. This contraction takes $\mathfrak l_{D^2}$ into $\mathfrak l_D$. Indeed on complexification the left and right multiplication operators by any matrix $x$ both have $c_a$-value $\Tr(x)/d_a$. Expand the Hamiltonian into products to obtain the assertion.

Compare \eqref{eq:tan} for the first copy and for the placement replacing just one slot $j$ by the matching slot in the second copy. In the first placement the two commutant terms give scalar multiples of $I_T,p_D$. In the second placement the term with $p_D$ vanishes, the identity term gives an operator on $j$ alone, and the contracted $Y^\sigma$ acts only on the other slots. Hence for every $j$,
\[
 Y\in\mathfrak l_D+\lin\{I_T,p_D\}
     +\operatorname{End}(V_j)\otimes I_{\widehat j}
     +I_j\otimes\operatorname{End}(V_{\widehat j}),
\]
where $\widehat j$ denotes the remaining slots, and $V_j$ denotes the Hermitian matrix space in that slot.

To intersect these conditions decompose the endomorphisms on each slot as $\R I\oplus\ker c_a$ and group the tensor terms by the subset on which the second summand occurs. The Lie algebra splits over the same subsets. Indeed each Hamiltonian tensor with traceless entries exactly on a nonempty subset gives a commutator supported on that subset, by the multiplication formula for $c_a$. Also $p_D$ is supported on the entire set. On any subset of size at least two choose $j$ in it. Only the Lie algebra term and possibly $p_D$ can contribute to that component of $Y$. This leaves only separate single-slot terms modulo $\mathfrak l_D+\lin\{I_T,p_D\}$. For a permutation $P$ of identical letters within the first copy, contract \eqref{eq:tan} for that placement and for the original one against the same second copy. The left sides cancel on subtraction, giving $Y-PYP^{-1}\in\mathfrak l_D+\lin\{I_T,p_D\}$. Averaging makes the individual variations equal on identical letters. Since $\Tr\circ Y=0$, each remaining single-slot variation has trace output proportional to the local trace, as seen by using a traceless input on that slot. Subtract the corresponding scalar identities. We have proved
\[
 Y=Y_0+\sum_{j\in T}Y_{a(j)}^{(j)},\qquad
 Y_0\in\mathfrak l_D+\R(I_T-p_D),\qquad \Tr\circ Y_a=0,
\]
where $a(j)$ is the letter at position $j$.

Subtracting the corresponding sum over all slots of $B$ from $Z$ leaves a variation whose difference under conjugation by every placed $G_D'$ lies in $\mathfrak l_{D^2}$. These subgroups generate the full projective unitary group in closure. Indeed every pair of slots is contained in some placement, and two-wire unitaries generate as in Theorem~\ref{th:square}. Averaging now gives the remaining variation in $\mathfrak l_{D^2}+\R(I_B-p_{D^2})$, using its zero trace output.

We finish by turning this kernel calculation into a bound. The variations just found are exactly the tangent directions of changes
\[
 (H,J)\longmapsto (a H L_T,\,b J L_B),
\]
where $L_T,L_B$ are products of identical trace-preserving changes on equal letters and $a,b$ are conjugations times maps $p_r+s(I-p_r)$ with $s$ near one, on their respective spaces. Change $C_i$ to $a C_i a^{-1}$ at the same time. These are still conjugations. The expression inside the distance in \eqref{eq:align} is conjugated by $b$, which normalizes $G_{D^2}'$, so the bounds persist. Conversely all these changes preserve the exact condition at the identity, proving equality of the tangent spaces.

Choose a linear complement to these directions in the space of pairs of trace-preserving variations. By the inverse function theorem the changes can be made tending to identity so that $(H-I,J-I)$ lies in this complement. Indeed choose independent parameter directions spanning the kernel and apply the theorem to the projection onto that kernel. If the norm of the remaining pair were unbounded relative to $\epsilon$ along a subsequence, divide by that norm and pass to a unit limiting variation. Subtract $C_i^\sigma$ before taking the difference quotient in \eqref{eq:align}. Both $C_i^\sigma$ and a nearest group element lie on the same smooth group manifold, and the residual divided by the norm tends to zero. The limit thus satisfies precisely the linearized condition above, even when $C_i$ varies with the sequence. It would lie both in the kernel and its complement, a contradiction. Therefore the changed $H,J$ are $I+O(\epsilon)$. Undoing the notation, $L_T^{-1}H^{-1}C_iH L_T$ is within $O(\epsilon)$ of a conjugation, proving the claim with the inverse letter changes.
\end{proof}

\subsection{A pair of postselected circuits}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:hidden}]
The marginal residuals give $\mathbf 1^{\mathsf T}M=\mathbf 1^{\mathsf T}+O(\epsilon)$ for $M=g,h$ by the bound on $L^{-1}$. Both absolute determinants are $1+O(\epsilon)$ by the determinant gap, and the same estimates hold on all placements in $TT$.

In these fixed limiting coordinates the hypotheses of Lemma~\ref{lem:moment} hold on $T,TT$ up to an $O(\epsilon)$ error in sending each body into its positive hull. This follows from \eqref{eq:hiddenstep} and the marginal residuals. To get the exact inclusion needed there, add to each placed map a term $C\epsilon\,v\Tr$ for an internal state $v$ with an interior ball of fixed radius and sufficiently large fixed $C$. Such balls exist by convergence to a full-dimensional base and convexity. Indeed if the error is $z=O(\epsilon)$, even with nonzero trace,
\[
 C\epsilon v+z=(C\epsilon+\Tr z)
 \left(v+\frac{z-(\Tr z)v}{C\epsilon+\Tr z}\right).
\]
For large fixed $C$ the first factor is positive and the second lies in the ball. The determinant and normalization residuals remain $O(\epsilon)$. Undo this perturbation after applying the lemma. Lemma~\ref{lem:overlap} applies since the nearby conjugations $C_i$ from $T$ give \eqref{eq:align} by the estimate on $TT$. This gives the ratio estimate of part (1) in product coordinates tending to the limiting ones. Uniformity follows by the same subsequence argument.

\paragraph{Bounded words.}
In these coordinates use as ideal gates the two nearby conjugations and all their placements. On any fixed power of $T$ the limiting gates generate a dense positive semigroup of unitary conjugations. Its closure is a group by recurrence. It contains all unitaries on any placed $T$, hence on any two slots since $T$ has two of every letter. The Lie algebra argument of Theorem~\ref{th:square} works for unequal sizes as well. Thus at any fixed coarse precision a finite list of words suffices, also along the subsequence by continuity. In each model the ideal word is evaluated with its own nearby gates. The corresponding physical word, rescaled by one factor $1/p$ per gate, gives the ideal action up to $O(\epsilon)$ on all actual normalized inputs with any fixed reference. At step $j$ the rescaled input is positive with mass at most $(1+C\epsilon)^j$ by \eqref{eq:hiddenstep}. Apply that estimate at each step and telescope through the remaining ideal conjugations. This argument never applies a physical map to a signed approximation.

\paragraph{One programmable effect.}
Write $\mathcal L$ for the correlation matrix of the visible source in orthonormal Hermitian coordinates, $\mathcal B$ for $N/p$ in the corresponding bilinear coordinates, and $V$ for the ideal first gate. Then
\[
 \mathcal L\mathcal B=V+O(\epsilon),\qquad
 \|\mathcal L^{-1}\|+\|\mathcal B\|=O(1).
\]
Use a fresh independent physical substate $\gamma$ with visible column $y=\Pi_T\gamma$. Put $E_\gamma=b(\gamma\otimes\,\cdot\,)/p$ and $r_y=y^{\mathsf T}\mathcal B$. For every physical substate $z$ on $TR'$,
\[
 \big\|\Pi_{R'}((E_\gamma\otimes\id)z)
 -(r_y\otimes I)\Pi_{TR'}z\big\|_1
 \le C_{R'}u_{TR'}(z)\delta_T/p.
\]
Condition first on each reference readout, replace the two independent inputs successively by their sections, and sum with the corresponding masses. In particular the rescaled output is positive with mass bounded by a fixed multiple of the input mass. This argument makes no assertion about evaluating $b$ directly on an arbitrary entangled pair with hidden information.

Fix a finite collection of powers $X=T^m$ including $T,TT$ and all powers needed for padding and program preparations below. Include powers containing $XX'$ and $YX'$ for each Choi comparison from input $X$ to output $Y$, with $X'$ a copy of $X$. The circuits on a selected power use gates on its double, where we already have the bounded-word estimate. They require no recursive state estimate on that double. Let $s$ be the maximum over these $X$ and pure projectors of their trace-norm distance to the visible base. Let $o$ be the largest distance from a visible state on $TT$ to the density matrices. Both are $o(1)$ by qualitative convergence. For a fixed basis projector $P_0$ on $T$ let $t$ be the minimum trace-norm distance of the row $y^{\mathsf T}\mathcal B$ to $P_0$ in trace pairing over visible substates $y$. We have
\begin{equation}\label{eq:couple}
 t\le C_0(s+o+\epsilon).
\end{equation}
Indeed let $\mathcal L_+$ be the correlation matrix of a nearest density matrix to the source. The row $P_0 V^{-1}\mathcal L_+$ is a positive substate. Approximate it within $s$ by convexity and scaling, then multiply by $\mathcal B$. This proves \eqref{eq:couple}. Independent uses on $X$ give a product row $e_X$ within $O_m(t)$ of $P_0^{\otimes m}$ with operational error $O(\epsilon)$ relative to that row. Apply one readout at a time, conditioning on the remaining registers as references. All rescaled intermediate masses stay bounded since the rows are bounded and $m$ is fixed.

\paragraph{Two small derivatives.}
On a power $X$ of Hilbert dimension $q\ge4$ write $P=|0\rangle\langle0|=P_0^{\otimes m}$. Given a unitary on $XX$ define
\[
 A_U(x,z,y)=\Tr_2[(I\otimes y)U(x\otimes z)U^*],\qquad
 f_U=A_U/\Tr A_U.
\]
This same formula has two uses. In the preparation circuit, prepare $x,z$ and read $y$ on the second output. In the effect circuit, prepare $y$ on an auxiliary, apply $U^*$ to the input and auxiliary and read $x,z$ on the outputs. Trace duality gives the unnormalized row $A_U$. We normalize this row only as a mathematical functional.

For every unit vector $v$ choose an orthonormal completion $v,v_1,\ldots,v_{q-1}$. Fix $0<\alpha<1/\sqrt{2(q-1)}$. For the preparation circuit prescribe columns of $U$ by
\[
 |00\rangle\mapsto |v,0\rangle,\quad
 |a0\rangle\mapsto \alpha|v_a,0\rangle+\sqrt{1-\alpha^2}\,r_a,\quad
 |0a\rangle\mapsto s_a\quad(1\le a<q),
\]
where the $r_a,s_a$ are orthonormal in the complement of $\C^q\otimes|0\rangle$. Complete to a unitary. At $(P,P,P)$ the normalized value is $P_v=vv^*$. The derivatives in $z,y$ vanish. In $x$, compression onto the second zero coordinate gives the matrix with columns $v,\alpha v_a$ acting by congruence. Normalization removes its order-one term proportional to $P_v$, giving derivative $O_q(\alpha)$. Restricted to pure variations of $x$ this derivative in ray coordinates is $\alpha I$.

For the effect circuit prescribe instead
\[
 |00\rangle\mapsto w=\beta|v,0\rangle+\alpha\sum_{a=1}^{q-1}|v_a,a\rangle,
 \qquad \beta=\sqrt{1-(q-1)\alpha^2}.
\]
Choose the $2(q-1)$ orthonormal columns for $|a0\rangle,|0a\rangle$ orthogonal both to $w$ and to $\C^q\otimes|0\rangle$. This is possible since $q(q-1)-1\ge2(q-1)$. At the same triple the trace is $\beta^2$ and the normalized value is again $P_v$. The derivatives in $x,z$ vanish by the chosen orthogonality. In $y$ the contraction with $w$ is congruence of $y^{\mathsf T}$ by the matrix with columns $\beta v,\alpha v_a$. Its normalized derivative is $O_q(\alpha)$ as $\alpha\to0$, and on rays is $\alpha/\beta$ times complex conjugation. This is invertible over $\R$.

\paragraph{From a coarse word to a fine estimate.}
For pure triples the normalized outputs are pure when defined. The inverse function theorem in ray charts, with the unitary as a parameter, gives an exact ideal solution for every nearby target and every nearby unitary by adjusting just the prepared ray $x$ in the first circuit or $y$ in the second. The other two entries stay at $P$. Choose $\alpha$ first so the three derivatives on the full Hermitian spaces have arbitrarily small norms, then shrink the neighborhoods to retain this bound up to a factor two and a trace lower bound, say $1/3$. Shrink once more to neighborhoods with closures inside these bounds. Their sizes may depend on $\alpha$, which is fixed before passing down the sequence. A finite cover of projective space suffices. For each neighborhood choose a bounded positive word near its specified unitary in the first circuit or near its \emph{inverse} in the second. In the latter case use the adjoint of the ideal word as parameter $U$. There is no physical inversion. Coarse precision suffices because the ideal solution can be adjusted after the word is fixed.

Replace prepared rays by visible states within $s$, and each fixed ideal row by $e_X$. For actual inputs the error relative to the formula with these substituted arguments is $O_\alpha(\epsilon)$ by the bounded word and row estimates, including conditioning on any fixed reference. In particular the preparation output can be normalized physically, with denominator bounded away from zero in rescaled units. The mean value inequality on the indicated neighborhoods now gives, for any fixed $c>0$ by taking $\alpha$ sufficiently small,
\[
 s\le c(s+t)+C_c\epsilon,\qquad
 \Tr(P_v x')\ge -c(s+t)-C_c\epsilon
 \quad(x'\in\Pi_X\Omega_X).
\]
For the second inequality the actual effect has nonnegative value. Divide its approximation by the trace of the substituted row, bounded below, and use uniform boundedness of visible inputs. All factors depending on the fixed powers can be included before choosing $\alpha$. The inequalities hold eventually since $s,t\to0$.

On $TT$ test a least-eigenvalue ray and remove negative eigenvalues, renormalizing the positive part. For trace-one matrices this costs twice the total negative mass in trace norm. Thus $s+o\le C_1 c(s+t)+C'_c\epsilon$ with $C_1$ independent of $c$. Choose $c$ so $C_1 c(1+C_0)<1/2$ in \eqref{eq:couple}. Absorption gives $s+o+t=O(\epsilon)$. The second inequality now controls outer excess on every selected power. Convexity gives the inner estimate, and padding by independent states and taking partial traces transfers both bounds to factors. This proves (1).

\paragraph{From preparations to an instrument.}
Pad first to maps from $X=T^m$ to itself. Choose a fixed coarse word on $XX$ whose ideal unitary pulls the two output rows $P\otimes P$ back to the projector onto a vector $w$ near a maximally entangled vector. Its smallest Schmidt coefficient stays bounded below. Reading both outputs with $e_X$ implements the row $ww^*$ to $O(\epsilon)$ after a common rescaling. For each Kraus matrix $K$ of the desired instrument choose a program $z_K$ on an output and a program register by
\[
 (I\otimes\langle w|)(z_K\otimes\psi)=K\psi\quad\text{for all }\psi .
\]
For amplitude matrices $Z_K,W$ of $z_K,w$ this is $Z_K\overline W=K$. Trace preservation gives
\[
 b_*=\sum_K\|z_K\|^2=\Tr[(\overline W^{-1})^*\overline W^{-1}]
 =\sum_j s_j(W)^{-2}=O_q(1)
\]
where $s_j$ are singular values. Use at most $q^2$ Kraus matrices per label. Draw each nonzero $K$ with probability $\|z_K\|^2/b_*$. Prepare the normalized program within $O(\epsilon)$ on $XX$ and apply the same successful row to its second wire and the input. The first wire is the output. If the word length is $\ell$, the common scalar is $c=b_*p^{-(\ell+2m)}$ for the $\ell$ gates and $2m$ programmed rows. After merging by label the total error is at most $C\epsilon\sum_K\|z_K\|^2$, even for arbitrarily small individual Kraus terms. This gives \eqref{eq:scaled}. Include all unsuccessful branches in failure. The proof uses only a fixed number of powers, including doubles of the padded registers. For general types extend the desired instrument by discard and fixed preparations, then supply padding and discard unused outputs. In the ideal formula the unused inputs are traced out, so any independent normalized physical padding suffices.

\emph{Bounding actual instruments.}
For (3) write $d_X=\prod_{a\in X}d_a$ counting multiplicity and set $L_i=\Pi_Y D_i j_X J_X^{-1}$. These maps are uniformly bounded and their sum preserves trace. On any fixed reference they simulate the visible action of the actual instrument to $O(\delta_X)$ by applying the section estimate after conditioning on the reference readout, exactly as in \eqref{eq:hiddenstep} but without the factor $1/p$. Apply this to the prepared approximation to a maximally entangled state on $XX'$. The normalized Choi matrices of $L_i$ are within $O(\epsilon+\delta_X)$ of positive matrices $K_i$ by (1), scaling the output state bound by each outcome mass. Their marginal sum $S=\sum_i\Tr_Y K_i$ is within that order of $I/d_X$. For sufficiently small error conjugating all blocks on $X'$ by $(d_X S)^{-1/2}$ gives an exact quantum instrument with the same error order. If the error is larger, boundedness suffices by increasing the constant. The Choi correspondence on fixed spaces and the section estimate give the claim on every specified reference.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cal}]
Here $\delta_X=0$ for every word. Limiting tests can be replaced by actual tests within $\epsilon$ in table norm, keeping gaps at least $\kappa/2$ and residuals $O(\epsilon)$, with no lower bound on $p$. The ratio estimate transfers back by bounded inversion. For one direction of cone approximation, take a map in $\Q$ of norm at most one. Apply it with a reference to a physical state within $O(\epsilon)$ of a maximally entangled projector. Its output is in the physical cone with bounded mass. The outer estimate therefore puts its normalized-convention Choi matrix within $O(\epsilon)$ of a positive matrix. Conversely a CP map of norm at most one can be scaled down by a fixed dimension-dependent factor and completed to a quantum instrument by a replacement branch. Part (2) and the uniformly conditioned input bases give a rescaled event approximating the original map in Frobenius norm. In both directions radially projecting an approximant of norm above one onto the unit ball costs at most another copy of the error.
\end{proof}

\subsection{Estimating purity and success from imperfect data}

The quantitative argument also certifies the source. With hidden information the effective middle test is determined on independently supplied inputs. Its action on an arbitrary entangled input is not determined by these data. Nevertheless, the sharp success bound survives by testing the complementary branch on the two outer arms.

\begin{corollary}[Robust purity and an observable success bound]\label{cor:purity}
Under Theorem~\ref{thm:hidden}, let $n=D^2$. In the original probability coordinates let $m$ minimize
\[
 \|gm-m\|_2^2+\|hm-m\|_2^2
 \quad\text{subject to }\mathbf 1^{\mathsf T}m=1,
 \qquad
 p_{\rm tab}=(n\,m^{\mathsf T} L^{-1}m)^{-1}.
\]
For small enough error this minimizer is unique. In the product coordinates of the theorem the visible source and conditional output are within $O(\epsilon)$ in trace norm of pure projectors with a common list of Schmidt probabilities $(\lambda_j)_{j=1}^D$ bounded away from zero. The observed success probability satisfies
\begin{equation}\label{eq:purity}
 p\le p_{\rm tab}+O(\epsilon),\qquad
 p_{\rm tab}=\left(\sum_j\lambda_j^{-1}\right)^{-1}+O(\epsilon)
             \le 1/n+O(\epsilon).
\end{equation}
On independent preparations the successful effect divided by $p$ agrees to $O(\epsilon)$ with a rank-one effect up to scale. The source and output projectors and the trace-normalized rank-one effect each have squared overlap at least $n p_{\rm tab}-O(\epsilon)$ with some maximally entangled vector.
\end{corollary}
\begin{proof}
Use the subsequence and notation $\mathcal L,\mathcal L_+,\mathcal B,V$ from Theorem~\ref{thm:hidden}. In the limiting product coordinates the common fixed vectors of the limiting pair are exactly the multiples of the identity. The joint difference map in the minimization thus has a smallest singular value bounded away from zero on the zero-sum subspace. Since the maximally mixed column is fixed to $O(\epsilon)$ by the ratio estimate, the minimizer exists uniquely and represents $I/D+O(\epsilon)$.

Write $\tau$ for transpose and $P=\mathcal L_+\tau$, a completely positive map with the chosen nearby density matrix as its unnormalized Choi matrix, output first. We have
\[
 P^{-1}=\tau\mathcal B V^{-1}+O(\epsilon).
\]
For all density matrices $x,y$ the pairing $\Tr[y\,\mathcal B(x)]$ is at least $-O(\epsilon)$ by approximating both independently by physical preparations and using the product replacement bound for $b/p$. Thus $P^{-1}(x)\succeq-C\epsilon I$ on density matrices. In the limit $P$ is a completely positive order isomorphism. Indeed the inverse is positive and both maps remain bounded. Conjugating the output by $P(I)^{-1/2}$ in the limit gives a unital order isomorphism, whose adjoint preserves trace. By the automorphism argument of Theorem~\ref{th:square} and exclusion of transpose by complete positivity, the limiting map has one invertible Kraus operator.

\emph{Controlling the other Kraus operators.}
Use a Hilbert--Schmidt orthogonal Kraus list $K,K_1,\ldots$ from the spectral decomposition of the Choi matrix, with $K$ corresponding to the largest eigenvalue. Thus $K^{-1}$ stays bounded. Put $A_i=K^{-1}K_i$ and $t=\sum_i\|A_i\|_F^2=o(1)$. The output congruence by $K^{-1}$ turns $P$ into
\[
 P'(x)=x+\sum_i A_i x A_i^* .
\]
Its inverse still sends density matrices to matrices bounded below by $-C\epsilon I$, enlarging $C$ if needed. For a unit vector $v$ let $Q=vv^*$ and put $z=(P')^{-1}(Q)+C\epsilon I$. Then $z\succeq0$, $z=Q+O(t+\epsilon)$ and $P'(z)=Q+O(\epsilon)$. Testing on $I-Q$ and dropping the nonnegative contribution of $z$ yields
\[
 \sum_i\|(I-Q)A_i v\|^2\le C'(\epsilon+t^2).
\]
For Haar-uniform $v$, writing $Q=vv^*$,
\[
 \mathbb E\|(I-Q)A v\|^2
 =\frac{\|A-\Tr(A)I/D\|_F^2}{D+1}.
\]
Indeed $\mathbb E Q^{\otimes2}=(I+\mathrm{Swap})/[D(D+1)]$ by unitary invariance on the symmetric square and trace one. Set $H=K^*K/\Tr(K^*K)$. Since $\Tr(H A_i)=0$ by orthogonality, Cauchy--Schwarz with $\|H-I/D\|_F^2\le1-1/D$ yields $\|A_i\|_F^2\le D\|A_i-\Tr(A_i)I/D\|_F^2$. Averaging and summing gives $t\le C''(\epsilon+t^2)$, hence $t=O(\epsilon)$.

Normalizing $K$ in Hilbert--Schmidt norm changes it by $O(\epsilon)$. Its vectorization now gives a pure projector $\Psi$ within $O(\epsilon)$ of the visible source. Write $\sigma,\rho$ for its two reduced matrices and $L_\Psi$ for its correlation map. Their spectra have a common positive lower bound by invertibility of $K$ with bounded inverse. The conditional table has correlation map $J_TgJ_T^{-1}\mathcal L$, so its visible state is within $O(\epsilon)$ of $\Psi'=(V\otimes\id)\Psi$. Also $\mathcal B=L_\Psi^{-1}V+O(\epsilon)$. Applying the exact matrix calculation of Corollary~\ref{cor:pairprob} to $\Psi,V$ gives the rank-one test description, the formula for $p_{\rm tab}$ and the overlap bounds, since the fixed column differs from $I/D$ by $O(\epsilon)$.

\emph{The failure branch.}
The two outer arms before conditioning have the product of the source marginals. Their substate for failure is obtained by subtracting $p$ times the conditional output. The outer state bound of Theorem~\ref{thm:hidden} applied to this substate therefore gives
\[
 \sigma\otimes\rho-p\Psi'\succeq -C\epsilon I .
\]
Conjugate by $(\sigma\otimes\rho)^{-1/2}$. The resulting rank-one term before multiplication by $p$ has trace $\Tr(\sigma^{-1})$. Indeed in Schmidt bases contraction against $\rho^{-1}$ gives the identity on the first space, unchanged by the first-side unitary $V$. This proves the first inequality of \eqref{eq:purity} without any assumption on the ambiguity of a joint readout of $TT$.
\end{proof}

\paragraph{A finite-sample implication for the two laws.}
Suppose the apparatus is fixed in advance and independent trials have the same laws on every repetition. For $0<\epsilon<1/2$ and $0<\alpha<1$, take $s$ direct observations for $\widehat L$, and in a separate run stop at the $s$th success to form $\widehat R$. Write $N$ for the number of conditioning trials and $\widehat p=s/N$. For $p>0$ the expected number of conditioning trials is $s/p$. It suffices to take
\begin{equation}\label{eq:sample}
 s\ge\epsilon^{-2}\max\{2(n^2\log 2+\log(4/\alpha)),\ 12\log(4/\alpha)\}.
\end{equation}
With probability at least $1-\alpha$ both entrywise $\ell^1$ errors are at most $\epsilon$ and
\[
 (1-\epsilon)\widehat p\le p\le(1+\epsilon)\widehat p .
\]
Indeed, the accepted readouts are independent samples of the conditional law, even conditional on the success times. For either table, maximize the signed empirical difference over $2^{n^2}$ choices of signs and apply the one-sided Hoeffding bound $e^{-s\epsilon^2/2}$ for variables in $[-1,1]$. For the lower confidence limit on $p$, at least $s$ successes by $\lfloor(1-\epsilon)s/p\rfloor$ trials has probability at most $\exp(s(\log(1-\epsilon)+\epsilon))\le e^{-s\epsilon^2/2}$ by the exponential moment bound for a binomial count. For the upper limit, the expected count by $\lfloor(1+\epsilon)s/p\rfloor$ trials is at least $(1+\epsilon/2)s$ since $s\epsilon\ge2$. The binomial lower-tail bound gives probability at most $e^{-s\epsilon^2/12}$ of fewer than $s$ successes. A union bound proves the claim.

On this event, empirical marginal and absolute determinant residuals at most $\epsilon$, empirical gaps at least $2\kappa$ (including the margin below $1/2$ in the spectral test), and an independently established bound $\delta_T\le\epsilon(1-\epsilon)\widehat p$ imply the hypotheses of Theorem~\ref{thm:hidden} with gaps $\kappa$ and residuals $O(\epsilon)$ for sufficiently small $\epsilon$. Indeed determinant and marginal errors are Lipschitz on bounded tables, and the gap tests are uniformly continuous away from singular $L$. The least-squares fixed column and $p_{\rm tab}$ also change by $O(\epsilon)$ on these data by the conditioning established in Corollary~\ref{cor:purity}. If the separate ambiguity bound itself has failure probability $\alpha^\prime$, the joint failure bound becomes $\alpha+\alpha^\prime$ by a union bound. The sampling procedure does not estimate the ambiguity from these tables, compute the theoretical smallness threshold or give a uniform cap on the number of trials. A preassigned trial cap can be used by declaring an inconclusive result if the required successes are unavailable.

\section{Recovering normalized instruments}\label{sec:pool}
Return to the exact framework with $\LT$, $d=\dim V_A\ge4$ and $n=d^2$. In quantum geometry $d$ is the Hilbert dimension of $T$ and the square of that of $A$. The Fourier identities used below work for every integer $d\ge4$. We now use additional data. Keep the same \emph{arrangement} of source and readout. We impose no two-table spectral or commutant condition from Theorem~\ref{th:pair}. Index the $n$ outcomes by $\Gamma=\mathbb Z_d^2$ and let $P_j$ act by translation, $P_j e_k=e_{j+k}$. Use an $n$-outcome middle measurement depending on $t$ modulo $2\pi$.

One can omit nearly all the separate conditional tables in a sweep of the setting. In this version the middle apparatus still has $n$ outcomes. In a run at setting $t$ reporting $j$, subtract $j$ from the left outer label modulo the grid and forget the middle outcome. Write $J_j(t)$ for the \emph{joint} table of the two outer labels and the event $j$, before relabelling. The pooled probability table and its ratio are
\begin{equation}\label{eq:pooled}
 M(t)=\sum_j P_j^{-1}J_j(t),\qquad G_t=M(t)L^{-1}.
\end{equation}
Only $M(t)$ is needed in the variable part of the test. In particular, no division by the probability of a middle outcome is made there.

Assume $M(t)$ continuous on the circle. Write $e=(1,0)$, $f=(0,1)$ and $h=2\pi/d$. At setting zero separately calibrate just the three outcomes $0,e,f$ of positive probability. For their conditional tables $R_j$ require
\begin{equation}\label{eq:anchor}
 R_e=P_eR_0,\quad R_f=P_fR_0,\quad
 \mathbf 1^{\mathsf T}R_0=\mathbf 1^{\mathsf T}L,\quad
 |\det R_0|=|\det L|>0 .
\end{equation}
Use the pooled $G_0$, which need not a priori equal $R_0L^{-1}$, for the common commutant test with $P_e,P_f$. Finally form the scalar
\begin{equation}\label{eq:poolscore}
 \mathcal B=\int_0^{2\pi}
 \left(\det G_t-
 \|G_tP_e-P_fG_{t+h}\|_F^2-
 \|G_tP_f-P_{-e}G_t\|_F^2\right)\frac{dt}{2\pi},
\end{equation}
where $\|\cdot\|_F$ denotes the Frobenius norm.

\begin{theorem}[A score using only the pooled variable data]\label{th:pooled}
Under $\LT$ and \eqref{eq:anchor}, $\mathcal B\le1$. Existence of the experiment above with scalar common commutant on the zero-sum space and $\mathcal B=1$ is equivalent to compatible complex quantum theory with all actual finite instruments. At equality under the commutant hypothesis the full branch laws are forced,
\begin{equation}\label{eq:allbranches}
 J_j(t)=P_j M(t)/n\qquad\text{for every $j,t$}.
\end{equation}

\end{theorem}
\begin{proof}
Let $D_j(t)=J_j(t)L^{-1}$. These matrices are the actual events on an open input obtained by contracting a single fresh source with the middle measurement, by the two-copy formula of Theorem~\ref{th:pair} before dividing by success. Their sum maps $x$ to $(L\mathbf 1)\mathbf 1^{\mathsf T}x$. By \eqref{eq:anchor} the three normalized maps at zero are $B,P_eB,P_fB$ with $B=R_0L^{-1}$. Each preserves the unit and has absolute determinant one. The volume argument therefore puts all three in $K_T$, hence also $P_e,P_f$ and every $P_j$.

Consequently $G_t=\sum_jP_j^{-1}D_j(t)$ belongs to $\mathcal Q$ and preserves the unit. This assertion uses the classical relabelling only to compute the matrix. No implementation of an inverse gate is being assumed. We have $\det G_t\le1$, proving the bound. At equality the three continuous nonnegative contributions to $1-\mathcal B$ vanish identically. Indeed a positive value at any one setting would persist on an interval of positive measure. This inference uses continuity of the pooled table alone. Thus every $G_t$ belongs to $K_T$, and
\begin{equation}\label{eq:dial}
 G_tP_e=P_fG_{t+h},\qquad G_tP_f=P_{-e}G_t .
\end{equation}

If $G_t$ were constant, $G_0$ would normalize the translations by a quarter turn. On complexification the zero-sum space is the sum of the nontrivial character lines of the grid. The quarter turn permutes them in orbits of size at most four. There is more than one orbit since $d\ge4$. An orbit projection would be a nonscalar common commuting endomorphism. The real commutant condition excludes this since the equations are real. Hence some entry of $M(t)$ varies over a nondegenerate interval. In particular $K_T$ is infinite, and the commutant test gives irreducibility. Theorem~\ref{th:square} gives quantum geometry and $\Q=\CP$.

\paragraph{Individual probabilities.}
The corrected CP maps $P_j^{-1}D_j(t)$ sum to a unitary conjugation. Its Choi matrix has rank one, so branch proportionality \cite[Lemma~7]{werner} gives $D_j(t)=p_j(t)P_jG_t$ for nonnegative weights summing to one. Put $m=I/d$ in probability coordinates. It is fixed by all these conjugations, so evaluating the uncorrected sum on $m$ gives $L\mathbf 1=m$. Since $m$ is translation invariant it is uniform. Composing the sum on the right by $G_t^{-1}$ gives
\[
 \sum_j p_j(t)P_j=m\mathbf 1^{\mathsf T}.
\]
The regular action gives uniform weights by the same principle as \cite[Lemmas~5 and~24]{dxrg}. Here the branch form needed for this step came from saturation of the pooled score. A single column gives $p_j(t)=1/n$, proving \eqref{eq:allbranches}. In particular $B=G_0$. As in the purity argument of Theorem~\ref{th:pair}, the invertible CP factors associated to this outcome have CP inverses. The source is therefore pure, and its marginal makes it maximally entangled. The effects are maximally entangled projectors by the same inverse formula and probability $1/n$.

\paragraph{Translations and logical gates.}
Choose unitary representatives $X,Z$ of $P_e,P_f$. They commute up to a $d$th root of unity. For $W_{(a,b)}=X^a Z^b$ the identity $|\Tr W_j|^2=\operatorname{tr}_{\rm lin}P_j=0$ for $j\ne0$ shows that the $W_j$ form an orthogonal basis. If the root had order $k<d$, $X^k$ would commute with this basis and be scalar, contradicting the order of $P_e$. Thus the root is primitive. Rephase generators to have $d$th powers equal to identity. Applying powers of $X$ to an eigenvector of $Z$ gives a basis in which $X$ is cyclic shift and $Z$ a primitive phase. This recovers the unitary error basis structure of tight teleportation \cite{werner}.

We use the qudit shift rules of measurement-based computation \cite[Eqs.~(4.7)--(4.8)]{clark}. Here the two identities follow from the observed score. Represent a logical input $x$ physically by $P_k x$ with known $k=(a,b)$. From \eqref{eq:dial}, $G_tP_k=P_{(-b,a)}G_{t+ah}$. To apply $G_t$, use setting $t-ah$. Outcome $j$ gives the desired state with new error $j+(-b,a)$ and weight $1/n$. Logical translations require only a record update. The semigroup generated by these logical operations has compact group closure, with nonzero Lie algebra by nonconstancy. This algebra is invariant under the calibrated triple, so the commutant test gives all of $\mathrm{PU}(d)$ in closure. In fact the semigroup contains the nonconstant compact connected image of the circle. By \cite[Lemma~8]{qr9} a dense semigroup with such a subset in this compact group with irreducible adjoint action equals the group. Thus every logical one-wire conjugation has an exact finite word.

First apply $G_0^{-1}$ logically, then choose the setting for logical $G_0$ taking account of the recorded error. This gives a logical identity with known final error.

\emph{Several logical wires and destructive measurements.}
The cyclic addition $C|a,b\rangle=|a,a+b\bmod d\rangle$ normalizes the products of the $W_j$, as follows on the two shifts and two phase operators by direct substitution. Prepare two copies of the source with $C$ applied mathematically on the output arms, an available state by the geometry. Using these final steps on two input wires after the logical inverses gives the logical gate $C$ with new recorded local errors, since $C$ conjugates products of the incoming and newly recorded errors to products of the same kind.

Arbitrary one-wire unitaries and cyclic addition give every finite-register unitary up to phase by finite products \cite[Theorem~1.3]{bryl}. We recall the argument for this gate. Induct on the number of wires. Between an old register of dimension $q$ and one new wire, conjugating a phase operator on the new target by an addition or its inverse gives a product of two traceless nonzero phase operators, one on each side. Thus the complexified Lie algebra generated by the conjugates of the local Lie algebras contains a nonzero simple tensor in $\mathfrak{sl}_q(\C)\otimes\mathfrak{sl}_d(\C)$. Conjugating independently by the two local groups spans that entire tensor space by simplicity. Together with the local algebras it spans $\mathfrak{sl}_{qd}(\C)$. In fact the same argument uses only the linear span of conjugated local generators. Select a real basis from these generators. Their ordered exponentials cover a neighborhood of the identity by the inverse function theorem. Inverses are available, including $C^{-1}=C^{d-1}$, so connectedness proves the assertion.

For computational readout use the same identity protocol. In its last step supply $dL^{\mathsf T}(|0\rangle\langle0|)$ on the first measured arm in trace coordinates, normalized since the marginal is $I/d$. This replaces each branch by $d$ times its zero matrix element. For updated label $j$ the probability is $d^{-1}\langle0|W_j xW_j^*|0\rangle$. Grouping by shift gives a basis measurement. Dilation by initialized logical wires and a logical unitary therefore gives all destructive POVMs on powers, also on factors by padding. With all preparations available, two successive destructive measurements suffice for every actual finite instrument \cite[Theorem~1]{qr5}.

\paragraph{Realization.}
In full quantum theory use the standard maximally entangled source.

With $\zeta=e^{2\pi i/d}$, use $X|x\rangle=|x+1\rangle$, $Z|x\rangle=\zeta^x|x\rangle$ and the Fourier unitary $F|x\rangle=d^{-1/2}\sum_y\zeta^{xy}|y\rangle$. For a fixed sufficiently small $\lambda>0$ put
\[
 D_t|x\rangle=\exp\!\big(i\lambda\cos(t+2\pi x/d)\big)|x\rangle,
 \qquad G_t=\operatorname{Ad}_{F D_t}.
\]

Choose a rank-one projector $Q$ with $\Tr(QW_j)\ne0$ for every $j$. Each excluded condition is a proper polynomial zero set on unit vectors by polarization. The effects $W_j Q W_j^*/d$ form a covariant minimal informationally complete readout. Indeed the conjugation characters of the $W_j$ are pairwise distinct, so Fourier inversion recovers every basis coefficient and averaging gives the identity with the stated normalization. The middle effects represented in bilinear trace coordinates by $L^{-1}P_jG_t/n$ are maximally entangled projectors forming a basis measurement by orthogonality of the $W_j$ after common right multiplication. Their tables are $P_jG_t L/n$.

Since $D_t X=X D_{t+2\pi/d}$, $FXF^*=Z$ and $FZF^*=X^{-1}$, they obey \eqref{eq:dial}.

It remains to check the commutant at just $t=0$. Any commuting endomorphism is diagonal on $X^a Z^b$ for $(a,b)\ne(0,0)$. The multiplier of $X^aZ^b$ on the right in conjugation by $D_0$ is the function of $x$
\[
 \exp\!\big(i\lambda[\cos(2\pi(x+a)/d)-\cos(2\pi x/d)]\big).
\]
Its constant Fourier coefficient tends to one. For $a\ne0$ the coefficient of $\zeta^x$ has nonzero derivative at zero in $\lambda$, namely $i(\zeta^a-1)/2$ for $d>2$. Thus $G_0$ has nonzero entries from $(a,b)$ to $(-b,a)$ and, for $a\ne0$, also to $(-b-1,a)$. The finitely many requirements hold simultaneously for small positive $\lambda$. Commutation forces equal diagonal entries at the endpoints of each such pair. For every fixed nonzero second coordinate they therefore all agree, and quarter turns connect these rows to one another and to every remaining nonzero index. The common commutant is scalar. The calibrations hold and each conjugation has determinant one by connectedness. The score is one.
\end{proof}

\paragraph{A finite number of copies per trial.}
The rescaled deficit $(\det L)^2(1-\mathcal B)$ is an average of polynomials in the raw source and pooled probabilities. Indeed multiply the determinant term by $(\det L)^2$ to get $(\det L)(\det M(t))$, and use $M(t)\operatorname{adj}(L)$ in the two squared terms in place of $G_t$, where $\operatorname{adj}$ is the adjugate. Every monomial uses at most $3n$ copies of the source, counting two copies per pooled record. In an external statistical design with continuous sampling, draw a common uniform $t$, and use independent runs at the prescribed settings $t,t+h$ and independent direct source records. A product of the corresponding event indicators has the desired monomial as its conditional expectation. Sampling one monomial with probabilities proportional to the absolute coefficients and applying the signed normalization gives a bounded unbiased estimator. This sampling convention is additional to finite circuit randomization. Finite uniform grids give expectations converging to the integral by continuity. A finite sample cannot certify exact saturation.

\subsection{A dimension-independent estimate for the branches}
\begin{proposition}[Recovering individual branches]\label{prop:branch}
Assume quantum geometry with $\LT$ and \eqref{eq:anchor}. For each setting let $\delta=1-\det G_t$. There is a unitary conjugation $F_t$ such that
\[
 \sup_{\rho}\sum_j\|[(D_j(t)-P_j F_t/n)\otimes\id]\rho\|_1
 \le 4\sqrt{\delta},
\]
where $\rho$ ranges over all density matrices with arbitrary reference. For measurable branch data the minimal error averaged over settings is at most $4\sqrt{1-\mathcal B}$. The square-root exponent cannot be increased for this labelled comparison, even at fixed dimension. The pooled channel itself obeys the stronger estimate
\begin{equation}\label{eq:polar}
 \|G_t-F_t\|_{\rm ref}\le 8\delta/d\quad(0\le\delta\le 1/4),
\end{equation}
where the reference norm uses the same supremum for a single Hermiticity-preserving map.
\end{proposition}
\begin{proof}
Suppress $t$. Correct the branches by $P_j^{-1}$ and let $C_j$ be their normalized-convention Choi matrices, using a unit maximally entangled vector. Every branch is CP by extension positivity and the calibration makes each $P_j$ a unitary conjugation. Put $C=\sum_j C_j$, the Choi state of the channel $G$. For $\delta>1/4$ the labelled bound follows from the trivial bound two. For $\delta\le1/4$ use the determinant--purity argument of Wolf and Cirac \cite[Theorem~7, Eqs.~(17)--(19)]{wolf}. Write $\widetilde G$ for $G$ in Hilbert--Schmidt orthonormal coordinates. Its determinant is unchanged by similarity, while the Frobenius norm in this step need not equal the one in probability coordinates. The largest eigenvalue satisfies
\[
 \lambda\ge\Tr C^2=\|\widetilde G\|_F^2/n\ge|\det G|^{2/n}
\]
by reshuffling in orthonormal matrix coordinates and arithmetic--geometric means. For a corresponding unit eigenvector the Schmidt probabilities $\mu_i$ satisfy $\lambda\mu_i\le1/d$ by the input marginal. Hence $\sum_i\sqrt{\mu_i}\ge\sqrt{d\lambda}$, and a maximally entangled projector $\Phi_U$ aligned to its Schmidt bases has $\Tr C\Phi_U\ge\lambda^2$. Write $F_t=\Ad_U$. In fact, if $K$ is the Kraus matrix from this leading Choi eigenvector with $\|K\|_F^2=d\lambda$, the alignment is precisely the unitary polar factor $U$ of $K$ \cite{polar}. Put $D=I-K^*K\succeq0$. The remaining CP terms have total mass at most $\|D\|_\infty$ on any normalized input with reference. Also $\|K-U\|_\infty\le\|D\|_\infty$ since $K$ is a contraction. Expanding the difference between the two one-Kraus actions on either side of the input gives
\[
 \|G-F_t\|_{\rm ref}\le3\|D\|_\infty\le3d(1-\lambda)
 \le-6\log(1-\delta)/d\le8\delta/d.
\]
Wolf and Cirac also bound the distance to a unitary for a single channel. The remaining question here is how to control every labelled branch at once.

Let $V_{ja}$ be the corrected Kraus matrices with zero padding as necessary. Put $c_{ja}=\Tr(U^* V_{ja})/d$. Then
\[
 q_j=\sum_a |c_{ja}|^2=\Tr(C_j\Phi_U)\le1/n .
\]
Indeed the uncorrected Choi blocks sum to $\rho_0\otimes I/d$ for the first source marginal $\rho_0$. Testing one block against the translated maximally entangled projector costs at most $1/d^2$. Set $b_j=c_j/\sqrt{nq_j}$ for $q_j>0$, and take any vector of norm $1/\sqrt n$ otherwise. The two isometries stacking $V_{ja}$ and $b_{ja}U$ in an environment labelled by $(j,a)$ have squared Hilbert--Schmidt difference
\[
 2d\left(1-\sum_j\sqrt{q_j/n}\right)
 \le 2d(1-\lambda^2).
\]
Purify the input, keep $j$ as a classical label and discard the other environment. Trace-norm error is at most twice the operator-norm difference of the isometries, bounded by $2\sqrt{2d(1-\lambda^2)}$. Since $1-\lambda^2\le -4\log(1-\delta)/n$ and $-\log(1-\delta)\le4\delta/3$ for $\delta\le1/4$, the claim follows for $d\ge4$. Undoing corrections does not affect the error. By convexity and Schmidt decomposition the reference may be restricted to dimension $d$. Compactness and continuity then make the minimum measurable, and Jensen's inequality gives the average bound.

For sharpness take the Fourier realization and rotate the two orthonormal middle vectors with labels $0,e$ through angle $s\sin t$, fixing the others. The three calibrations at zero persist. All score terms vary smoothly in $s$, and the score has a maximum at $s=0$, hence deficit $O(s^2)$. The same holds pointwise for the determinant deficit. For a maximally entangled input the corrected Choi blocks at $0,f$ differ by trace norm $2|\sin(s\sin t)|/n$. Indeed contraction with the maximally entangled source identifies the middle basis vectors with the corresponding normalized Choi vectors by a fixed conjugate isometry up to factor $1/\sqrt n$. The $f$ block is unchanged. The triangle inequality against any common proposed block gives the lower bound, also of order $|s|$ after averaging.
\end{proof}

\subsection{Linear approximation from a single calibrated setting}

Use only the source, readout and one $n$-outcome middle measurement at $t=0$. Retain the three positive-probability calibrations \eqref{eq:anchor} exactly. Set $G=G_0=\sum_jP_j^{-1}D_j(0)$ and $\delta=1-\det G$. No continuity or other setting is required. The following algebraic tests use the calibrated $B=R_0L^{-1}$, even when $B\ne G$. Put $U=B^4$, $V=P_eUP_e^{-1}$ and $W=\ker\mathbf 1^{\mathsf T}$. Require
\begin{equation}\label{eq:gatecal}
 [U,V]\ne0,\qquad \max_{\lambda\in\operatorname{spec} U}|\lambda-1|<1/2,
 \qquad \{B|_W,P_e|_W,P_f|_W\}'=\R I ,
\end{equation}
where the prime denotes the common real commutant. These tests establish geometry, while $\delta$ controls accuracy after the geometry has been identified.

\begin{theorem}[Normalized instruments from one setting]\label{th:grid}
Under $\LT$, \eqref{eq:anchor} and \eqref{eq:gatecal}, the geometry is quantum and $\Pos=\CP$. For $0\le\delta\le1/4$ any unitary conjugation on $T^m$ admits an actual channel with error at most
\begin{equation}\label{eq:stop}
 \frac{8m n^m}{d}\,\delta+2(1-n^{-m})^k
\end{equation}
for every integer cutoff $k\ge1$. Errors are in reference norm. For any fixed instrument type and $0\le\delta\le\epsilon\le1/4$ with $\epsilon>0$, each quantum instrument can be approximated by an actual instrument of the same type to $O(\epsilon)$, using the sum of output trace norms with arbitrary reference as in Proposition~\ref{prop:branch}. There is no rescaling or additional failure label. Constants may depend on $d$, the type and the embeddings into powers of $T$. At zero deficit every finite instrument lies in operational closure. Full quantum theory realizes the hypotheses at zero deficit.
\end{theorem}
\begin{proof}

\emph{Infinitude from the calibration.}
As in Theorem~\ref{th:pooled}, the calibration puts $B,P_e,P_f$ in
$K_T$. Choose an invariant inner product. The spectral bound gives
$\|U-I\|=\|V-I\|<1/2$ in its operator norm. Starting with $Z=U$, form
$Z'=ZVZ^{-1}V^{-1}$ repeatedly. Then
\[
 \|Z'-I\|=\|[Z-I,V-I]\|\leq 2\|V-I\|\|Z-I\| .
\]
Noncommutation with $V$ persists. Otherwise $ZVZ^{-1}=Z'V$ would
commute with $V$. Each complex spectral projection $E$ of $V$ would
commute with $ZEZ^{-1}$ and be within $2\|Z-I\|<1$ of it. Distinct
commuting orthogonal projections have distance one, so $Z$ would
preserve every eigenspace of $V$. Thus the iteration produces infinitely
many elements. An invariant subspace for the calibrated triple in $W$ would have a commuting orthogonal projection, scalar by \eqref{eq:gatecal}. This proves irreducibility.
Theorem~\ref{th:square} gives quantum geometry. The attained middle
effect for $B$ also gives $\Pos=\CP$. Indeed on $T^m$ contract its
rescaled tensor power against the product source with
$\Lambda\circ(B^{-1})^{\otimes m}$ applied mathematically to the output arms,
for any completely positive map $\Lambda$ on $T^m$. This is an available
preparation up to scale since $B$ is a unitary conjugation. The
contraction gives $\Lambda$, and padding and discarding give arbitrary types.

\emph{Changing the output of the source.}
Write $D_j=D_j(0)$. For any unitary conjugation $\mathcal A$ on $T^m$ the simultaneous branches
\[
 \big(\mathcal A D_{\mathbf j}\big)_{\mathbf j\in\Gamma^m},\qquad
 D_{\mathbf j}=D_{j_1}\otimes\cdots\otimes D_{j_m},
\]
are physically available. Prepare the state $(\mathcal A\otimes\id)\omega^{\otimes m}$ with output arms grouped first, then perform the $m$ middle measurements on the other arms and the input. This single preparation exists by quantum geometry and availability of the entire state base. No gate implementing $\mathcal A$ on an unknown state is required. In particular the probabilities of the labels $\mathbf j$ do not depend on $\mathcal A$ for a fixed input.

\emph{An adaptive correction.}
Use the unitary conjugation $F=F_0$ from \eqref{eq:polar}, $F_m=F^{\otimes m}$, $P_{\mathbf j}=\bigotimes_iP_{j_i}$ and $N=n^m$. Adaptive teleportation with a geometric stopping rule has a precedent in Nielsen's ideal measurement protocol \cite{nielsen}. We estimate the error on the sum over all internal outcomes, allowing the individual maps $D_j$ to be imperfect.

Carry a classical record specifying a desired unitary correction $C$, initially the target conjugation. On an active branch draw $\mathbf l$ uniformly from $\Gamma^m$, independently of the current input. Use the preceding preparation with
\[
 \mathcal A=C F_m^{-1}P_{\mathbf l}^{-1}.
\]
After outcome $\mathbf j$, update the record to
\[
 C'_{\mathbf j}=C F_m^{-1} P_{\mathbf j}^{-1}\mathcal A^{-1}.
\]
If $\mathbf j=\mathbf l$ then $C'_{\mathbf j}=I$ and we stop. Otherwise continue with the actual output and the new record. After $k$ stages return the current output even on branches that have never matched. All these choices are finite. The construction is existential and uses the inferred matrix coordinates together with access to arbitrary state preparations. The two tables alone need not supply a list of physical devices for those preparations. Inverses in the formulas are used only for specifying preparations and classical records.

For an actual active substate $\sigma$ of mass $w$, possibly with a reference, the mass stopped in one step is
\[
 \frac{1}{N}\sum_{\mathbf l}\Tr D_{\mathbf l}(\sigma)=w/N ,
\]
where reference identities are suppressed. This uses trace preservation of $\mathcal A$ and of $\sum_{\mathbf j}D_{\mathbf j}$. No individual outcome needs to have constant probability.

To compare successive stages, sum the actual outputs with the recorded corrections applied \emph{mathematically} at the active leaves, leaving stopped leaves unchanged. At depth zero this gives the desired output. Conditionally on the draw, the contribution from one active parent after a further step is
\begin{equation}\label{eq:cancel}
 \sum_{\mathbf j} C'_{\mathbf j} \mathcal A D_{\mathbf j}(\sigma)
   = C F_m^{-1}G^{\otimes m}(\sigma).
\end{equation}
The matched child is included with its identity correction. By tensor telescoping and \eqref{eq:polar}, the trace distance to $C(\sigma)$ in the unhalved norm is at most $8m\delta w/d$. After $r$ stages total active mass is exactly $(1-1/N)^r$. Summing errors costs at most $8mN\delta/d$. Dropping the mathematical corrections on the final active leaves costs at most twice their mass. This proves \eqref{eq:stop}, uniformly over references. Take $k=\lceil N\log(2/\epsilon)\rceil$ for error $O(\epsilon)$. The cancellation in \eqref{eq:cancel} is unavailable if the internal labels themselves must be reproduced.

\emph{Destructive readout and output labels.}
As in Theorem~\ref{th:pooled}, the calibrated translations are Weyl conjugations in a suitable basis. Let $Q_s=|s\rangle\langle s|$ in that basis. In trace coordinates the substates $L^{\mathsf T}(Q_s)$ have masses $r_s=\Tr[Q_s L(I)]$ summing to one. Draw $s$ with these probabilities, skipping any zero weight. Prepare $L^{\mathsf T}(Q_s)/r_s$ on the measured arm and measure it together with the input. For $j=(a,b)$ report $s-a$ modulo $d$. The joint substate on a reference for $s,j$ is exactly the $s$-th diagonal block of $(D_j\otimes\id)(\sigma)$, by conditioning the original source on its first arm. Only the listed states and a classical draw are needed. Summing at fixed reported $l$ gives
\[
 \sum_{j=(a,b)}\langle l+a|D_j(\sigma)|l+a\rangle
     =\langle l|G(\sigma)|l\rangle .
\]
Precede this measurement by the channel approximating $F^{-1}$ from \eqref{eq:stop}. Equation~\eqref{eq:polar} and trace-norm contraction give a computational readout with $O(\epsilon)$ error.

For Kraus matrices $K_{ia}$ of a target instrument choose a containing power of $T$ large enough for the input, output, a label register and a discarded environment. Extend the isometry
\[
 |\psi\rangle\longmapsto\sum_{i,a}K_{ia}|\psi\rangle\otimes|i\rangle\otimes |a\rangle
\]
with fixed pure padding to a unitary on that power. The environment size can be bounded using the input and output dimensions. Simulate the unitary, measure each label wire by the preceding readout, assign unused strings to a fixed label, and discard the environment. The number of stages of this dilation is fixed apart from the cutoffs. The summed errors add by contraction, including on systems retained as references. Only the final instrument labels are exposed. Taking $\epsilon$ arbitrarily small at $\delta=0$ proves the closure statement.

\emph{Realization.}
In the notation of the Fourier construction in Theorem~\ref{th:pooled}, with $F$ again denoting the Fourier matrix, take
$B=\Ad_{FD_0}$. At $\lambda=0$, $(FD_0)^4=I$ and its derivative is
$iH$, where $H=X+X^*+Z+Z^*$ is the sum of the four Fourier conjugates
of $(Z+Z^*)/2$. The diagonal
$X(Z+Z^*)X^*-(Z+Z^*)$ is nonconstant, so it fails to commute with
$X+X^*$ by inspection of adjacent entries. Thus $[H,XHX^*]$ is
nonzero and traceless. The coefficient of $\lambda^2$ in $[U,V]$
is consequently the nonzero map $Y\mapsto-[[H,XHX^*],Y]$.
A sufficiently small fixed positive $\lambda$ gives the spectral
bound and scalar commutant simultaneously, with $\det G=1$.
\end{proof}

\paragraph{Finite grid.}
If $d$ settings $t=\ell h$ are used, let $\mathcal B_d$ denote \eqref{eq:poolscore} with the integral replaced by their uniform average. Under the same exact calibrations and \eqref{eq:gatecal}, $\delta\le d(1-\mathcal B_d)$ by nonnegativity of each deficit term. Thus the error is $O(\epsilon)$ for $\mathcal B_d\ge1-\epsilon$ at fixed type and $d$. For the Fourier realization the grid score is one.

\paragraph{An exact four-setting instance.}
For $d=4$ take $u=(1,2+i,3i,4-2i)^{\mathsf T}$, $W_{a,b}=X^a Z^b$ and readout effects
\[
 a_j=(35I+W_j u u^* W_j^*)/700 .
\]
Use $D_0=\operatorname{diag}(z,1,\bar z,1)$ with $z=(1023+64i)/1025$ and cyclic shifts of its diagonal at successive settings. These are the grid values above with $e^{i\lambda}=z$. The readout is informationally complete since all coefficients $u^* W_j u$ are nonzero, as can be checked by direct substitution. The commutator stack for $B,P_e,P_f$ on the zero-sum space has rank 224 modulo 13. The squared spectral distance for $B^4$ is at most $64|z-1|^2=256/1025<1/4$, by telescoping from $F^4=I$. To check noncommutation of conjugations, put $S=(FD_0)^4$ and $R'=XSX^*$. Reducing modulo 13 with $i\mapsto5$, the first rows of $SR'$ and $R'S$ are $(0,4,11,0)$ and $(3,3,5,5)$, with first two-column minor one. Thus the gates do not commute even up to phase.

\paragraph{Why the linear order cannot generally be improved.}
Take qubit words, $T$ a pair, and use the preceding four-dimensional example with the standard maximally entangled source. Allow all preparations, permutations of individual wires, discards, destructive single-qubit computational measurements, the indicated readout on pairs, and the following noisy destructive middle measurements. With probability $1-z$ perform the ideal measurement, and with probability $z$ discard both registers and report a fixed label $j_*\notin\{0,e,f\}$. The noise choice is internal and unavailable for control. Close under finite circuits and classical operations as in Section~2. The input wires of each measurement are consumed. These are quantum circuits so $\LT$ holds, and the computational measurement supplies distinguishable states.

For $0<z<1/2$ the three conditional calibrations are unchanged. The pooled channel is $(1-z)G_t^{\rm ideal}+z\Delta$, with $\Delta(x)=I\Tr(x)/4$. The shift relations still hold and $\delta=1-\mathcal B_4=1-(1-z)^{15}$. Consider any actual channel on a qubit tested on half a maximally entangled pair. Before the first destructive operation touching the input wire, it has merely been routed, independently of the other systems and records. A computational measurement or discard breaks its entanglement with the reference. Each other destructive primitive has an input-independent discard component of weight at least $z$. For the readout this follows from $a_j\ge I/20$ for all sixteen labels, by subtracting $zI/16$ from each effect. Conditioning on the history before the first such operation, this component leaves every possible output separable from the reference, even after further processing.

The target is conjugation by the traceless qubit shift. A separable state has overlap at most $1/2$ with its normalized Choi vector. If the input is never touched, returning it gives zero overlap with that vector, and returning any other wire gives a separable output. Thus the overlap of the actual Choi state is at most $1-z/2$. Testing the target projector yields trace-norm error at least $z\ge\delta/15$, also in closure. The three conditional calibration tables stay fixed throughout, although each corresponding success probability changes to $(1-z)/16$. This is a worst-case lower bound for a fixed target type.

\section{Conclusion}
\noindent The type of experimental data determines which operational assertion can be made.
\begin{center}
\small
\begin{tabular}{@{}p{.45\linewidth}@{\hspace{.04\linewidth}}p{.50\linewidth}@{}}
\toprule
Data and hypotheses & Guarantee on the given systems\\
\midrule
Limiting pair in Theorem~\ref{th:pair} & Quantum geometry and closed rescaled CP cones\\[3pt]
Attained pair in Theorem~\ref{th:pair} & Every CP ray has a physical representative\\[3pt]
Imperfect laws in Theorem~\ref{thm:hidden} & Linear visible-state error and instrument simulation with a common scale\\[3pt]
Calibrated continuous score in Theorem~\ref{th:pooled} at saturation & Every quantum instrument with its specified branch probabilities\\[3pt]
One calibrated setting in Theorem~\ref{th:grid} & Linear instrument error in the determinant deficit and closure at zero\\
\bottomrule
\end{tabular}
\end{center}
The two probability laws recover symmetries because the same source can be used with either orientation. Irreducibility and infinitude on a doubled generator then constrain every tensor power. The deterministic stability estimate controls the visible geometry at linear order on fixed registers, even for a rare success when hidden information is proportionally smaller. Joint normalization is a separate operational question. The pooled test supplies the missing branch weights, and the continuous and single-setting tests give distinct guarantees of exact implementation and approximation.

\end{document}